\documentclass[11pt,reqno,letterpaper]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{longtable}
\usepackage{array}
\usepackage{xcolor}
\definecolor{paperlink}{RGB}{0,0,114}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=paperlink,citecolor=paperlink,urlcolor=paperlink,
  pdftitle={Vanishing of homology growth for S-arithmetic subgroups of classical groups}}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\FP}{\mathrm{FP}_\infty}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\tors}{\mathrm{tors}}
\newcommand{\lk}{\operatorname{lk}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\lean}[1]{\texttt{#1}}
\begin{document}

\title[Vanishing of homology growth for $S$-arithmetic groups]{Vanishing of homology growth for $S$-arithmetic subgroups of classical groups}

\author[]{Brandon Barker}
\urladdr{https://brandonbarker.me/proofs/}


\begin{abstract}
For a finite index subgroup $\Lambda$ of a group $\Gamma$, let $b_j(\Lambda;K)=\dim_K H_j(\Lambda;K)/[\Gamma:\Lambda]$ and $t_j(\Lambda)=\log|H_j(\Lambda;\mathbb{Z})_{\mathrm{tors}}|/[\Gamma:\Lambda]$, with trivial coefficients. We say that homology growth of $\Gamma$ vanishes in degrees $j\le n$ if, along every sequence of finite index subgroups in which each element of infinite order fixes a vanishing proportion of the cosets, $t_j\to 0$ and $b_j\to 0$ uniformly over all fields $K$, for every $j\le n$. Let $F$ be a number field and $S$ a finite set of places of $F$ containing the archimedean ones. First, let $(V,h)$ be a nondegenerate hermitian space of dimension $m\ge 2$ over a central division algebra $D$ of degree $d$ over a quadratic extension $E/F$, with an involution of the second kind. If some place of $S$ splits in $E$ and either $h$ is anisotropic or $d=1$, then homology growth vanishes in degrees $j\le m-2$ for every $S$-arithmetic subgroup of $\mathrm{SU}(V,h)$. Second, let $(V,h)$ be an anisotropic quadratic form over $F$, hermitian form over $E$, or hermitian or skew-hermitian form over a quaternion division algebra, in $\ell$ variables. Certain places $v\in S$ are assigned a weight $w_v$, equal to $\lfloor(\ell+1)/(s+1)\rfloor$ for an integer $s$ between $1$ and $5$ depending on the type of the form and of $v$, or to $\max\{1,\lfloor\min(p,q)/2\rfloor\}$ at real places where the form has indefinite signature $(p,q)$. When $w_v\ge 1$, homology growth vanishes in degrees $j\le w_v-1$ for every $S$-arithmetic subgroup of the group of isometries of reduced norm one. The proofs use algebraic cheap rebuilding for actions with infinitely many orbits of cells on complexes of subspaces. Both theorems have been formalized in Lean.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $\Gamma$ be a group and $\Lambda\subseteq\Gamma$ a subgroup of finite index. For an integer $j\ge 0$ and a field $K$ consider the normalized quantities
\[
b_j(\Lambda;K)=\frac{\dim_K H_j(\Lambda;K)}{[\Gamma:\Lambda]},\qquad
t_j(\Lambda)=\frac{\log\abs{H_j(\Lambda;\Z)_{\tors}}}{[\Gamma:\Lambda]},
\]
where the coefficients are trivial. When $\Gamma$ is a lattice in a semisimple Lie group, these measure the homology of finite covers of the associated locally symmetric space per unit of volume. One asks in which degrees $j$ they tend to zero as $\Lambda$ runs through a sequence of subgroups whose index tends to infinity. Where the bibliography lists a preprint, numbers of statements and sections refer to that version.

\subsection{Background}

Over the rationals the answer is classical. By L\"uck's approximation theorem~\cite[Theorem~0.1]{Luc}, along a residual chain of finite index normal subgroups $b_j(\Lambda;\Q)$ converges to the $j$-th $L^2$-Betti number. Ab\'ert, Bergeron, Biringer, Gelander, Nikolov, Raimbault and Samet carried the notion of Benjamini--Schramm convergence over to locally symmetric spaces and proved the same convergence along uniformly discrete Benjamini--Schramm convergent sequences of uniform lattices~\cite[Corollary~1.4]{7s}. The $L^2$-Betti numbers of a symmetric space vanish outside the middle dimension~\cite[Section~1]{BV}, and together these facts give vanishing of rational Betti number growth below the rank~\cite[Section~1.5]{CEP}. Calegari and Emerton~\cite[Theorem~1.1]{CE} and Bergeron, Linnell, L\"uck and Sauer~\cite[Theorem~1.1]{BLLS} obtained power-saving error terms in $p$-adic towers.

Much less is known for torsion and for coefficients in finite fields. Bergeron and Venkatesh conjectured that along nested chains of congruence subgroups of a cocompact arithmetic group, with coefficients in an arithmetic module, the limit of the normalized logarithmic torsion exists and vanishes except possibly in one degree~\cite[Conjecture~1.3]{BV}. Li, L\"oh, Moraschini, Sauer and Uschold conjectured that for irreducible lattices in a semisimple Lie group of real rank $r\ge 2$, with finite center and no compact factors, both $\dim_{\mathbb F_p}H_j(\Gamma_i;\mathbb F_p)$ and $\log\abs{H_j(\Gamma_i;\Z)_{\tors}}$, divided by the covolume, tend to zero for all $j<r$ along every sequence whose covolume tends to infinity, and in particular along every residual chain in a fixed lattice~\cite[Conjecture~1.15]{CEP}. Bader and Sauer~\cite[Conjecture~83]{BS} and Bader~\cite[Conjecture~5.2]{Bad} restated this conjecture.

In degree one the conjecture is largely settled. Ab\'ert, Gelander and Nikolov proved that the rank gradient and the torsion growth in first homology vanish for right-angled lattices in simple Lie groups of higher rank~\cite[Theorems~2 and~4]{AGN}, with a logarithmic rate for congruence subgroups of cocompact right-angled arithmetic groups~\cite[Section~5.1, Theorem~31]{AGN}. Their examples include cocompact lattices in $\mathrm{SO}(n,2)$, treated through a connected orthogonality graph of subspaces of signature $(2,1)$~\cite[Section~6.1, Proposition~32]{AGN}, and cocompact lattices in $\mathrm{SL}_n(\R)$ coming from hermitian forms over a quadratic extension of a totally real field~\cite[Theorem~5]{AGN}. For the latter they use tori of norm-one units and the central element $\operatorname{diag}(u^{1-n},u,\dots,u)$~\cite[Section~6.2, Lemma~37 and Theorem~38]{AGN}. Along Benjamini--Schramm convergent sequences of torsion-free lattices in higher rank, Fr\k{a}czyk, Mellick and Wilkens proved vanishing over prime fields~\cite[Theorem~B]{FMW} and Slutsky proved it for torsion~\cite[Theorem~1.1]{Slu}.

In higher degrees, Ab\'ert, Bergeron, Fr\k{a}czyk and Gaboriau introduced the method of \emph{cheap rebuilding} and proved that $b_j$ and $t_j$ tend to zero for $j<r$ along every Farber sequence in an arithmetic subgroup of a connected semisimple group of $\Q$-rank~$r$~\cite[Theorems~11.3 and~11.4]{ABFG}. The argument uses the action on the rational Tits building, whose stabilizers contain infinite unipotent groups. Of their quantitative bound for principal congruence subgroups the authors write: ``Theorem~11.1 is empty for uniform lattices''~\cite[Section~11]{ABFG}. The method also applies to reducible products, such as products of free groups~\cite[Example~10.18]{ABFG}. The authors of~\cite{CEP} describe as part of their motivation a programme to tackle~\cite[Conjecture~1.15]{CEP} by a dynamical approach, using orbit equivalence techniques to extend this result to lattices of smaller rational rank~\cite[Section~1.5]{CEP}; see also~\cite[Remark~1.6]{CEP}. Other possible approaches are discussed in~\cite[Section~3.2.3]{BS}, among them the higher-dimensional cost studied by Ab\'ert, Gaboriau and Tanushevski, which is known to us from the abstract of a talk~\cite{Tan}. In the second version of their paper, of September 2016, Ab\'ert, Gelander and Nikolov had already observed that this approach, then work in progress, did not apply to cocompact lattices, and concluded: ``we do not know a cocompact lattice with vanishing second torsion homology growth over Farber sequences''~\cite[Section~8.4]{AGN}.

Two unrefereed manuscripts from the collection \emph{The arithmetic tensor curve}~\cite{OAI1,OAI2}, dated 30 December 2026 and released the following day, contain related results for split groups. For the split simply connected group of type $E_6$ over a totally imaginary field, and along one principal tower $(\Gamma_k)$ of depth~$k$, \cite[Theorem~119.1]{OAI2} shows that $\log(1+\dim H_j(\Gamma_k;\mathbb F_2))=o(k)$ for $j$ below the total rank; the same section recalls~\cite[Conjecture~1.15]{CEP}. For split $\mathrm{SL}_N$ over a field with a unit of infinite order, \cite[Theorem~303.1]{OAI1} shows that $\mathrm{SL}_N(F_w)$ acts trivially through degree $2N-3$ on cohomology in characteristic $p$ in a tower whose level varies at a finite place $w\nmid p$. Its proof joins two copies of the rational building and uses units of infinite order that are central in the stabilizers modulo the unipotent radical. As in the proof of Proposition~\ref{prop:comb} below, it maps a finite-type free resolution to this complex and works in a subcomplex with finitely many orbits of simplices that contains the image.

This paper shows that cheap rebuilding applies to $S$-arithmetic subgroups of classical groups attached to anisotropic forms. The rational Tits building is replaced by complexes built from subspaces of the underlying quadratic or hermitian space. These actions have infinitely many orbits of cells. That is harmless here, because the ambient group is shown independently to be of type $\FP$.

\subsection{Main results}

\begin{definition}\label{def:vanish}
A sequence $(\Lambda_i)_{i\in\N}$ of finite index subgroups of a group $\Gamma$ is \emph{admissible} if for every $\gamma\in\Gamma$ of infinite order the proportion of the cosets in $\Gamma/\Lambda_i$ fixed by $\gamma$ tends to zero. \emph{Homology growth of $\Gamma$ vanishes in degrees $j\le n$} if for every admissible sequence $(\Lambda_i)$ and every $j\le n$ the following hold: for each $i$ the group $H_j(\Lambda_i;\Z)_{\tors}$ is finite and $H_j(\Lambda_i;K)$ is finite dimensional for every field~$K$; $t_j(\Lambda_i)\to 0$; and for every $\varepsilon>0$ one has $b_j(\Lambda_i;K)<\varepsilon$ for all fields $K$ and all large~$i$.
\end{definition}

A Farber sequence~\cite[Definition~10.1]{ABFG} satisfies the same condition for every nontrivial element, so every Farber sequence is admissible. This includes every decreasing sequence of finite index normal subgroups with trivial intersection~\cite[Section~1]{ABFG}.

Throughout, $F$ is a number field and $S$ is a finite set of places of $F$ containing all archimedean places. For a place $v$ of $F$ and a finite-dimensional $F$-algebra $D$ we write $D_v=F_v\otimes_FD$. A place $v$ \emph{splits} in a quadratic extension $E/F$ if $E_v\cong F_v\times F_v$, and a quaternion algebra $D$ over $F$ is \emph{split} at $v$ if $D_v\cong M_2(F_v)$.

Let $D$ be a division algebra, finite dimensional over $F$, with center $E\supseteq F$ and degree $d$ over~$E$, and let $\iota$ be an $F$-linear involution of~$D$. A \emph{hermitian} (respectively \emph{skew-hermitian}) form on a finite-dimensional right $D$-vector space $V$ is a biadditive map $h\colon V\times V\to D$ with $h(x,yc)=h(x,y)c$ and $h(y,x)=\iota(h(x,y))$ (respectively $h(y,x)=-\iota(h(x,y))$). It is \emph{anisotropic} if $h(x,x)=0$ only for $x=0$. Dimensions of subspaces of $V$ are taken over~$D$. We write $G(F)$ for the group of $D$-linear isometries of $(V,h)$ whose reduced norm, computed in the central simple $E$-algebra $\operatorname{End}_D(V)$, equals one. In the cases below this is the group of $F$-points of the special unitary or special orthogonal group of the form~\cite[Sections~2.3.2--2.3.3 and Proposition~2.15]{PR}.

An \emph{$S$-arithmetic subgroup} of $G(F)$ is a subgroup $\Gamma\subseteq G(F)$ that is commensurable with the stabilizer in $G(F)$ of $L_S=\mathcal O_{F,S}L$ for some finitely generated $\mathcal O_F$-submodule $L\subseteq V$ spanning $V$ over~$F$.

\begin{mainthm}\label{thm:A}
Let $E/F$ be a quadratic extension, $D$ a central division algebra of degree $d\ge 1$ over~$E$, and $\iota$ an $F$-linear involution of $D$ that is nontrivial on~$E$. Let $(V,h)$ be a nondegenerate hermitian space over $D$ of dimension $m\ge 2$. Suppose that some place of $S$ splits in~$E$, and that either $h$ is anisotropic or $d=1$. Then for every $S$-arithmetic subgroup $\Gamma$ of $G(F)=\mathrm{SU}(V,h)$, homology growth of $\Gamma$ vanishes in degrees $j\le m-2$.
\end{mainthm}

The second theorem concerns anisotropic forms $(V,h)$ of dimension $\ell$ of the following four types.
\begin{enumerate}
\item[(O)] $D=E=F$, $\iota$ is the identity and $h$ is a symmetric bilinear form.
\item[(U)] $D=E$ is a quadratic extension of~$F$, $\iota$ is its nontrivial automorphism and $h$ is hermitian.
\item[(C)] $E=F$, $D$ is a quaternion division algebra over~$F$, $\iota$ is its canonical involution, characterized by $x+\iota(x)\in F$ and $\iota(x)x\in F$ for all $x\in D$, and $h$ is hermitian.
\item[(D)] $D$ and $\iota$ are as in (C) and $h$ is skew-hermitian.
\end{enumerate}

For integers $s\ge 1$ and $n\ge 0$ put $\omega_s(n)=\lfloor(n+1)/(s+1)\rfloor$. At a real place $v$ in type (O), or in types (U) and (C) when $D_v$ is a division algebra, the values $h(x,x)$ lie in~$F$. Let $p$ and $q$ be the largest dimensions of subspaces of $V$ on whose nonzero vectors $h(x,x)$ is positive, respectively negative, at~$v$, and put $\rho=\min(p,q)$. Let $\omega(0)=0$ and $\omega(\rho)=\max\{1,\lfloor\rho/2\rfloor\}$ for $\rho\ge 1$. Table~\ref{tab:weights} assigns a \emph{weight} $w_v$ to certain places. All other places have weight zero.

\begin{table}[htbp]
\caption{Weights in Theorem~\ref{thm:B}.}\label{tab:weights}
\centering
\begin{tabular}{@{}lll@{}}
\toprule
Type & Place $v$ & Weight $w_v$ \\
\midrule
(C) & $D_v$ split & $\omega_1(\ell)=\lfloor(\ell+1)/2\rfloor$ \\
(O) & complex & $\omega_2(\ell)=\lfloor(\ell+1)/3\rfloor$ \\
(D) & real, $D_v$ a division algebra & $\omega_2(\ell)=\lfloor(\ell+1)/3\rfloor$ \\
(U) & finite, not split in $E$ & $\omega_3(\ell)=\lfloor(\ell+1)/4\rfloor$ \\
(O) & finite & $\omega_5(\ell)=\lfloor(\ell+1)/6\rfloor$ \\
(O), (U), (C) & real, $D_v$ a division algebra & $\omega(\rho)$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{mainthm}\label{thm:B}
Let $(V,h)$ be an anisotropic form of one of the types \textup{(O)}, \textup{(U)}, \textup{(C)}, \textup{(D)}, and let $\Gamma$ be an $S$-arithmetic subgroup of $G(F)$. For every $v\in S$ with $w_v\ge 1$, homology growth of $\Gamma$ vanishes in degrees $j\le w_v-1$.
\end{mainthm}

\subsection{Relation to the question}\label{sec:relation}

Theorems~\ref{thm:A} and~\ref{thm:B}, as stated and as formalized, concern abstract groups of matrices. Their connection with cocompact lattices and with local ranks rests on classical facts from the literature, which lie outside the formal proof and are not used in it. We consulted~\cite{BHC} and~\cite{Tit} in their Russian translations.

By the theorems of Borel and Harish-Chandra~\cite[Theorems~11.6 and~12.3]{BHC}, an arithmetic subgroup of a reductive group that is anisotropic over $F$ is a cocompact lattice in the product of the groups of points at the archimedean places, and the same holds for $S$-arithmetic subgroups and the product over~$S$~\cite[Theorems~4.17 and~5.7]{PR}. The rank over $F$ of the group attached to $(V,h)$ equals the Witt index of~$h$~\cite[Proposition~2.15]{PR}. Thus the groups of Theorem~\ref{thm:B}, and those of Theorem~\ref{thm:A} with $h$ anisotropic, are cocompact lattices in this sense.

The cocompact lattices in $\mathrm{SL}_n(\R)$ constructed by Ab\'ert, Gelander and Nikolov~\cite[Section~6.2]{AGN} arise from the standard hermitian form in $n$ variables over a quadratic extension of a totally real field in which exactly one real place splits. The form is anisotropic because it is definite at the other real places, so these lattices satisfy the hypotheses of Theorem~\ref{thm:A} with $m=n$ and $d=1$.

In general the group of Theorem~\ref{thm:A} is an outer form of $\mathrm{SL}_{md}$. At a place $v$ that splits in~$E$ it becomes the group $\mathrm{SL}_{md/d_v}$ over a division algebra of degree $d_v$, of rank $md/d_v-1$~\cite[Table~II]{Tit}, \cite[Examples~8.1.7 and Proposition~18.5.7]{Mor}. Consequently the range $j\le m-2$ is the full range below the local rank when $D$ remains a division algebra at~$v$ and $v$ is the only place of $S$ at which the group is isotropic.

For the rows of Table~\ref{tab:weights}, the local groups and their ranks can be read off from~\cite[Table~II]{Tit} and~\cite[Propositions~18.5.6 and~18.5.7]{Mor}. The underlying isotropy of forms over local fields is recorded in~\cite[Claims~6.1 and~6.2]{PR}; the standard reference~\cite[Chapter~10]{Sch} is known to us through citing works such as~\cite[Section~6.6]{PR}. In the first row the local group is $\mathrm{Sp}_{2\ell}$, of rank~$\ell$. In the second row it is the complex orthogonal group $\mathrm{SO}_\ell$, whose rank is the absolute rank $\lfloor\ell/2\rfloor$, and in the third it is $\mathrm{SO}^*(2\ell)$, also of rank $\lfloor\ell/2\rfloor$. At finite places in types (U) and (O) the rank is at least $\lfloor(\ell-2)/2\rfloor$ and $\lceil(\ell-4)/2\rceil$ respectively. In the last row the local group is $\mathrm{SO}(p,q)$, $\mathrm{SU}(p,q)$ or $\mathrm{Sp}(p,q)$, of rank~$\rho$~\cite[Proposition~8.1.8 and Remark~8.1.9]{Mor}. The range of Theorem~\ref{thm:B} is therefore roughly one third to two thirds of the local rank, and in the last row degree two requires $\rho\ge 6$.

Conjecture~1.15 of~\cite{CEP} concerns arbitrary sequences of irreducible lattices. Our theorems bear on its clause about residual chains in a fixed lattice, within the ranges stated. For subgroups of one lattice, normalizing by the index is equivalent to normalizing by the covolume. The conclusion is uniform over all coefficient fields, whereas the conjecture fixes a prime. Statements attached to finite places lie outside the scope of the conjecture. With respect to~\cite[Conjecture~1.3]{BV}, only trivial coefficients are covered.

\subsection{What was known and what is new}

Several cases covered by the theorems were known: degree zero; rational Betti number growth below the rank~\cite{Luc,7s}; degree one for higher-rank lattices~\cite{AGN,FMW,Slu}; and degrees $j<r$ for arithmetic groups of rational rank~$r$~\cite[Theorem~11.4]{ABFG}, \cite[Remark~5.15]{CR}, which overlaps the isotropic case of Theorem~\ref{thm:A} for forms of Witt index~$r$, where $2r\le m$. The algebraic form of cheap rebuilding with finitely many orbits of cells is due to~\cite{ABFG,CR}, and infinitely many orbits had been treated on graphs~\cite[Lemma~5.4]{Usch}, by an idea attributed there to Gaboriau. The norm-one tori and an orthogonality graph of indefinite subspaces come from~\cite[Section~6]{AGN}. The acyclicity of subspace posets~\cite{Sol,DGM,Bac} and the finiteness properties of arithmetic groups~\cite{BS73,BS76} are classical and are proved again here in the form needed. Section~\ref{sec:acyc} gives the sources through which we know~\cite{Sol}.

To our knowledge the following is new.
\begin{itemize}
\item Vanishing of torsion growth and of Betti number growth in positive characteristic in degrees $j\ge 2$ below the rank for irreducible cocompact lattices, understood through the identifications of Section~\ref{sec:relation}. This content begins at $m\ge 4$ in Theorem~\ref{thm:A} and at $w_v\ge 3$ in Theorem~\ref{thm:B}. One qualification applies to the literal wording of~\cite[Section~8.4]{AGN}: torsion classes on a closed oriented manifold of dimension $N$ are dual in degrees $j$ and $N-1-j$~\cite[Section~1]{BV}, so~\cite[Theorem~1.1]{Slu} also yields degree two for compact quotients of $\mathbb H^2\times\mathbb H^2$, where that degree equals the rank.
\item A combination theorem for cheap rebuilding in all degrees that allows infinitely many orbits of cells (Proposition~\ref{prop:comb}). The device of selecting finitely many orbits by a map out of a finite-type free resolution also occurs, for a different purpose, in the proof of~\cite[Theorem~303.1]{OAI1}.
\item Its application to the poset of nondegenerate subspaces, with central norm-one tori in the flag stabilizers.
\item The weighted induction over products of isometry groups of orthogonal blocks, the choice of rank-selected posets, and the complex of pairwise orthogonal planes of signature $(1,1)$ with its acyclicity bound.
\item The resulting ranges for symplectic, orthogonal and unitary groups and, for isotropic hermitian forms with $d=1$, the extension of the range from $j<r$ to $j\le m-2$.
\end{itemize}

Among nearby recent work, the manuscripts~\cite{OAI1,OAI2} treat split groups outside the scope of Theorems~\ref{thm:A} and~\ref{thm:B}. Liu, McReynolds and Wen give lower bounds for rational Betti numbers of cocompact lattices in the rank-one group $F_4^{-20}$~\cite[Theorem~1.4]{LMW}. Zhang proposes a construction with vanishing torsion growth in first homology for a closed three-manifold~\cite{Zha}, and a note in a public repository discusses torsion growth in first homology in towers of $\mathrm{Sp}(n,1)$ lattices~\cite{Sau}.

\subsection{Limits}

Only subgroups of one fixed group $\Gamma$ are treated, only along admissible sequences, and only with trivial coefficients. The theorems give no rate of convergence. For $m=2$ or $w_v=1$ only the trivial degree zero is covered.

Theorem~\ref{thm:A} excludes isotropic forms over division algebras of degree $d>1$. Since it requires $m\ge 2$, it excludes lattices coming from division algebras themselves, and hence all cocompact lattices arising from inner forms of type~$A$, which are groups $\mathrm{SL}_m(D)$~\cite[Proposition~2.17]{PR}. As explained in Section~\ref{sec:relation}, it reaches the full range below the local rank only in special cases, and Theorem~\ref{thm:B} reaches part of that range.

Theorem~\ref{thm:B} treats only anisotropic forms and only the places listed in Table~\ref{tab:weights}. For instance, forms of type (D) at places where $D_v$ splits and forms of type (C) at finite places where $D_v$ is a division algebra have weight zero. Exceptional groups are not treated.

\subsection{Outline of the proofs}

Section~\ref{sec:cheap} develops cheap rebuilding in the algebraic form of~\cite{CR}. A group of type $\FP$ is cheap below degree $k$ if the evaluation of a finite partial resolution on any finite $\Gamma$-set is dominated up to homotopy, in degrees below~$k$, by a complex whose size is controlled by the short orbits of finitely many elements of infinite order. Along an admissible sequence this forces vanishing in degrees below~$k$. The combination theorem passes cheapness from the stabilizers of an acyclic complex to the ambient group. Because the ambient group has a finite partial resolution, only the finitely many orbits met by a map out of that resolution matter.

Section~\ref{sec:acyc} proves the acyclicity statements used later: the homological Solomon--Tits theorem with rank selection, the theorem of Devillers, Gramlich and M\"uhlherr on nondegenerate subspaces, and a bound for the complex of orthogonal planes of signature $(1,1)$.

In Section~\ref{sec:A} the group $\Gamma$ of Theorem~\ref{thm:A} acts on the poset of proper nonzero nondegenerate subspaces of~$V$. The stabilizer of a flag preserves the associated orthogonal decomposition. Its center contains an infinite cyclic group generated by a power of an isometry acting by scalars $z^{m-a}$ and $z^{-a}$ on a subspace of dimension $a$ and on its complement, where $z$ is a norm-one $S$-unit of infinite order in~$E$. Such a unit exists because some place of $S$ splits in~$E$.

In the other classical groups a decomposition $V=W\perp W^\perp$ usually contributes no infinite central subgroup. Section~\ref{sec:B} instead constructs elements of infinite order supported on subspaces of positive weight, and proves by induction over finite families of pairwise orthogonal blocks that the group preserving the blocks is cheap below their total weight. In the inductive step one block acts on a complex of its own decompositions: a rank-selected poset of subspaces in the first five rows of Table~\ref{tab:weights}, and the complex of orthogonal $(1,1)$-planes in the last.

Section~\ref{sec:fp} proves that all the groups involved are of type $\FP$, by Brown's criterion applied to coarse models built from lattices and positive definite forms. Appendix~\ref{app:lean} relates the text to the Lean formalization~\cite{Repo}.

\section{Cheap rebuilding with infinitely many orbits}\label{sec:cheap}

This section develops a version of the cheap rebuilding method of Ab\'ert, Bergeron, Fr\k{a}czyk and Gaboriau~\cite[Section~10]{ABFG} in the algebraic form given by Li, L\"oh, Moraschini, Sauer and Uschold~\cite[Sections~3 and~5]{CR}. The published combination theorems~\cite[Theorem~10.9]{ABFG}, \cite[Theorems~3.6 and~3.7]{CR} assume that the complex on which the group acts has finitely many orbits of cells in the relevant degrees. The complexes of subspaces used in this paper have infinitely many. We remove that assumption at the price of assuming that the ambient group is of type $\FP$. For graphs, a reduction to finitely many orbits appears in~\cite[Lemma~5.4]{Usch}, where the idea is attributed to Gaboriau.

Throughout this section $\Gamma$ denotes an arbitrary group.

\subsection{Complexes and finite type}

A \emph{$\Gamma$-complex} $X$ is a chain complex of $\Z\Gamma$-modules concentrated in degrees $i\ge -1$, with $X_{-1}=\Z$, in which each $X_i$ for $i\ge 0$ is a permutation module $\Z[B_i]$ on a given $\Gamma$-set $B_i$. The elements of $B_i$ are called \emph{cells} of degree~$i$, and the stabilizer of a cell is denoted $\Gamma_\sigma$. We say that $X$ is \emph{$k$-acyclic} if its homology vanishes in all degrees $i\le k$. Thus $(-1)$-acyclic means that the augmentation $X_0\to\Z$ is onto, and every complex is $(-2)$-acyclic. All maps and homotopies between $\Gamma$-complexes are $\Z\Gamma$-linear, and chain maps induce the identity on $X_{-1}$.

A \emph{finite partial resolution of length~$n$} is a $\Gamma$-complex $C$ on whose cells $\Gamma$ acts freely, with finitely many orbits, no cells above degree~$n$, and which is $(n-1)$-acyclic. The group $\Gamma$ is \emph{of type $\FP$} if it has a finite partial resolution of every length. By Brown~\cite[p.~46]{Bro87} this agrees with the usual definition.

We use the standard comparison facts in the following truncated form. If $C$ is free and $Y$ is $(n-1)$-acyclic, there is a chain map $C\to Y$ defined in degrees up to~$n$, and any two such maps are homotopic in degrees below~$n$. If moreover $q\colon Y\to X$ is a chain map that is surjective in degrees up to~$n$ and whose kernel is $(n-1)$-acyclic, every chain map $C\to X$ defined up to degree~$n$ lifts strictly through~$q$.

\begin{lemma}\label{lem:repl}
Let $X$ be a $\Gamma$-complex with finitely many orbits of cells and let $n\ge 0$. Suppose that for each $0\le i\le n$ and one cell $\sigma$ in each orbit of degree~$i$ a finite partial resolution $R_\sigma$ of $\Gamma_\sigma$ of length $n-i$ is given. Then there are a free $\Gamma$-complex $Y$ with finitely many orbits and no cells above degree~$n$, and a chain map $q\colon Y\to X$ that is surjective in all degrees up to~$n$ and has $(n-1)$-acyclic kernel. Moreover $Y$ is obtained from the complex consisting of the augmentation alone by successively taking, for $i=0,\dots,n$, the mapping cone of a map out of $\bigoplus_\sigma \Z\Gamma\otimes_{\Z\Gamma_\sigma}R_\sigma$ with its degrees shifted by $i-1$.
\end{lemma}

\begin{proof}
This is the construction of Brown~\cite[Lemma~1.5]{Bro82}; see also~\cite[Proposition~2.4]{CR}. Suppose a replacement $q\colon Y\to X$ of the $(i-1)$-skeleton has been built, surjective up to degree $i-1$ and with $(n-1)$-acyclic kernel. Let $P$ be the sum of the induced resolutions of the cells of degree~$i$, without augmentation and shifted so that $P_{i-1}$ maps onto $X_i$. The composite of this map with the differential $X_i\to X_{i-1}$ lifts through~$q$ to a chain map $f\colon P\to Y$. The mapping cone of~$f$, together with the map to~$X$ given by~$q$ on~$Y$ and by the augmentation of~$P$ on $P_{i-1}$, replaces the $i$-skeleton. The verification that the kernel stays $(n-1)$-acyclic is carried out in the modules \lean{Repl} and \lean{FP} of the formalization.
\end{proof}

If $X$ is $(n-1)$-acyclic, then so is~$Y$, and $Y$ is a finite partial resolution of length~$n$.

\begin{lemma}[Brown's criterion]\label{lem:brown}
Let $C^{(0)}\subseteq C^{(1)}\subseteq\cdots$ be an increasing sequence of $\Gamma$-invariant subcomplexes exhausting a $\Gamma$-complex, each containing the augmentation and with finitely many orbits of cells in each degree, such that every cell stabilizer is of type $\FP$. Suppose that for all $k$ and $i$ there is $l\ge k$ such that every $i$-cycle of $C^{(k)}$ bounds in $C^{(l)}$. Then $\Gamma$ is of type $\FP$. In particular this holds if $\Gamma$ acts on a single acyclic $\Gamma$-complex with finitely many orbits in each degree and stabilizers of type $\FP$.
\end{lemma}

\begin{proof}
This is one direction of~\cite[Theorem~2.2]{Bro87}. We build finite partial resolutions by induction on the length, starting from length $-1$, where $C$ consists of the augmentation alone. Let $C$ have length~$m$, choose a chain map from $C$ to some $C^{(k)}$ up to degree~$m$, and choose $l$ so that $m$-cycles of $C^{(k)}$ die in $C^{(l)}$. Let $Y$ be a replacement of $C^{(l)}$ up to degree $m+1$ given by Lemma~\ref{lem:repl}, and lift to a map $f\colon C\to Y$. Choose $g\colon Y\to C$ up to degree~$m$ and a homotopy~$\eta$ with $\partial\eta+\eta\partial=1-gf$ below degree~$m$. Attach to $C$ one orbit of free cells of degree $m+1$ along each of the cycles $(1-gf-\eta\partial)(c)$, for $c$ a representative cell of degree~$m$ of~$C$, and $g\partial(y)$, for $y$ a representative cell of degree $m+1$ of~$Y$. Every $m$-cycle $z$ of $C$ satisfies $fz=\partial y$ for some $(m+1)$-chain $y$ of~$Y$, so $z=(1-gf-\eta\partial)z+g\partial y$ now bounds.
\end{proof}

\begin{lemma}\label{lem:fp}
Finite groups and cyclic subgroups of arbitrary groups are of type $\FP$. The property passes to subgroups and overgroups of finite index, and if $N\trianglelefteq\Gamma$ and both $N$ and $\Gamma/N$ are of type $\FP$, then so is~$\Gamma$.
\end{lemma}

\begin{proof}
For finite groups truncate the bar resolution, and for infinite cyclic groups use the standard two-term resolution. A partial resolution of $\Gamma$ restricts to one of a finite index subgroup. For a finite index subgroup $H$, apply Lemma~\ref{lem:brown} to the complex of all finite sequences in $\Gamma/H$, whose stabilizers are finite intersections of conjugates of~$H$. For extensions, apply it to a partial resolution of $\Gamma/N$ regarded as a $\Gamma$-complex, whose stabilizers equal~$N$.
\end{proof}

\subsection{Domination and cheapness}

A \emph{based complex} is a chain complex $C$ of free abelian groups in degrees $i\ge 0$ with a chosen basis of each $C_i$. We regard it as the single based group $\bigoplus_i C_i$ with its differential $\partial$, and write $C_{<k}=\bigoplus_{i<k}C_i$. The norm $\lVert c\rVert$ of an element of a based free abelian group is the sum of the absolute values of its coefficients. The norm of a homomorphism is the supremum of the norms of the images of basis elements.

\begin{definition}\label{def:dom}
Let $C$ be a based complex and $k\ge 0$. A \emph{domination of $C$ below degree~$k$} consists of a based free abelian group $Q$ of finite rank with an endomorphism $\partial_Q$, and homomorphisms $u\colon C\to Q$, $v\colon Q\to C_{<k}$ and $\eta\colon C\to C$ such that
\begin{enumerate}
\item[(i)] $\partial_Q u=u\partial$ on $C_{<k}$ and $\partial v=v\partial_Q$ on~$Q$;
\item[(ii)] $\partial\eta+\eta\partial=1-vu$ on $C_{<k}$;
\item[(iii)] $\eta$ maps $C_i$ into $C_{<i+2}$.
\end{enumerate}
The \emph{rank} of the domination is the rank of~$Q$, and its \emph{norm} is the largest of the norms of $\partial_Q$, $v$, and the restrictions of $u$ and $\eta$ to $C_{<k}$.
\end{definition}

The group $Q$ carries no grading and $\partial_Q$ need not square to zero. This flexibility simplifies the bookkeeping. The notion takes the place of the quantitative homotopy retracts of~\cite[Section~5.1]{CR}.

\begin{lemma}\label{lem:dom}
Let $C$ and $C'$ be based complexes.
\begin{enumerate}
\item[(a)] \emph{Transfer.} Let $f\colon C\to C'$ and $g\colon C'\to C$ be homomorphisms that do not raise degrees, with $f$ commuting with differentials on $C_{<k}$ and $g$ on $C'_{<k+1}$, and let $\theta\colon C\to C$ raise degrees by at most one and satisfy $\partial\theta+\theta\partial=1-gf$ on $C_{<k}$. If these maps have norm at most $N$ in the relevant degrees and $C'$ has a domination below degree~$k$ of rank $R$ and norm $M$, then $C$ has one of rank $R$ and norm at most $N+MN^2+2MN+M$.
\item[(b)] \emph{Sums.} If $C$ and $C'$ have dominations below degree~$k$ of ranks $R,R'$ and norms $M,M'$, then $C\oplus C'$ has one of rank $R+R'$ and norm at most $M+M'$.
\item[(c)] \emph{Cones.} Let $f\colon C\to C'$ be a chain map of norm at most $N$, and let $\operatorname{Cone}(f)$ be $C\oplus C'$ with the degrees of $C$ raised by one and with differential $(x,y)\mapsto(-\partial x,fx+\partial y)$. If $C$ has a domination below degree $k-1$ of rank $R$ and norm $M$, and $C'$ one below degree~$k$ of rank $R'$ and norm $M'$, then $\operatorname{Cone}(f)$ has a domination below degree~$k$ of rank $R+R'$ and norm at most $2M+3M'+2MM'N$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Keep $(Q,\partial_Q)$ and take $uf$, $gv$ and $\theta+g\eta f$; compare~\cite[Lemma~5.7]{CR}. (b) Take direct sums; compare~\cite[Lemma~5.5]{CR}. (c) Write $(Q',\partial_{Q'},u',v',\eta')$ for the domination of~$C'$ and set the given maps to zero above the degrees where they are controlled. On $Q\oplus Q'$ put the differential $(a,b)\mapsto(-\partial_Q a,\,u'fv\,a+\partial_{Q'}b)$ and define
\begin{align*}
U(x,y)&=\bigl(ux,\;u'(f\eta x+y)\bigr),\\
V(a,b)&=\bigl(va,\;-\eta'fv\,a+v'b\bigr),\\
\Theta(x,y)&=\bigl(-\eta x,\;\eta'(f\eta x+y)\bigr).
\end{align*}
The identities of Definition~\ref{def:dom} follow by direct computation from those for the two given dominations. These are the formulas of~\cite[Proposition~5.6]{CR}, up to sign conventions.
\end{proof}

Let $C$ be a complex of free $\Z\Gamma$-modules with a finite $\Z\Gamma$-basis $I$, so that $C$ has $\Z$-basis $\Gamma\times I$. For a finite left $\Gamma$-set $\Omega$, the \emph{evaluation} $C_\Omega=\Z[\Omega]\otimes_{\Z\Gamma}C$ is the based complex with basis $\Omega\times I$, where $\Z[\Omega]$ is a right module through $\omega\cdot g=g^{-1}\omega$. For $\Omega=\Gamma/\Lambda$ this is the complex of $\Lambda$-coinvariants of~$C$. A $\Z\Gamma$-linear map of norm at most $N$ induces a map of evaluations of norm at most~$N$.

\begin{definition}\label{def:cheap}
For a finite subset $W\subseteq\Gamma$, a finite $\Gamma$-set $\Omega$ and an integer $T\ge 1$, let
\begin{equation}\label{eq:beta}
\beta_W(\Omega,T)=\frac{\abs{\Omega}}{T}+\sum_{\gamma\in W}\#\{\omega\in\Omega:\abs{\langle\gamma\rangle\omega}<T\}.
\end{equation}
A free based $\Z\Gamma$-complex $C$ is \emph{cheap below degree~$k$} if there are a finite set $W$ of elements of infinite order in $\Gamma$, a real number $\kappa\ge 0$ and an integer $e\ge 0$ such that for every integer $T\ge 1$ and every finite $\Gamma$-set $\Omega$ the complex $C_\Omega$ has a domination below degree~$k$ of rank at most $\kappa\,\beta_W(\Omega,T)$ and norm at most $(T+1)^e$.

The group $\Gamma$ is \emph{cheap below degree~$k$} if some finite partial resolution of $\Gamma$ of length at least $k$, with its augmentation discarded and one representative chosen in each orbit of cells, is cheap below degree~$k$. For an integer $w\ge 0$ we say that $\Gamma$ \emph{has weight~$w$} if $w=0$, or if $\Gamma$ is of type $\FP$ and is cheap below degree~$k$ for every $1\le k\le w$.
\end{definition}

Any bound on norms that is polynomial in $T$ is dominated by some $(T+1)^e$ for $T\ge 1$. The cost~\eqref{eq:beta} makes explicit the dependence on short orbits that is implicit in the definitions over Farber sequences~\cite[Section~10]{ABFG} and residual chains~\cite[Definition~5.9]{CR}. Weight $w$ corresponds roughly to the cheap $(w-1)$-rebuilding property of~\cite[Section~10]{ABFG}. The weights $w_v$ of Table~\ref{tab:weights} are chosen so that the groups considered there have weight $w_v$ in this sense.

\subsection{Permanence properties}

\begin{lemma}\label{lem:perm}
\begin{enumerate}
\item[(a)] An infinite cyclic group has every weight.
\item[(b)] If $C$ and $C'$ are free based $\Z\Gamma$-complexes of finite rank joined by $\Z\Gamma$-linear maps $f,g,\theta$ as in Lemma~\ref{lem:dom}(a), and $C'$ is cheap below degree~$k$, then so is~$C$.
\item[(c)] The cone of a $\Z\Gamma$-linear chain map from a complex cheap below degree $k-1$ to one cheap below degree~$k$ is cheap below degree~$k$.
\item[(d)] Let $H_1,\dots,H_r$ be subgroups of~$\Gamma$, let $-1\le s<k$, and for each $j$ let $R_j$ be a finite partial resolution of~$H_j$, all of the same length, that is cheap below degree $k-s$. Then $\bigoplus_j\Z\Gamma\otimes_{\Z H_j}R_j$, with degrees shifted by~$s$, is cheap below degree~$k$ over~$\Gamma$.
\item[(e)] If $\Gamma$ has weight~$w$, then so does every subgroup of finite index.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\Gamma=\langle a\rangle$ and use the resolution with one cell in each of degrees $0$ and~$1$. Its evaluation on $\Omega$ is the chain complex of the disjoint union of cycles formed by the orbits of~$a$, with a vertex $x$ and an edge from $x$ to $\tau x$ for each $x\in\Omega$, where $\tau$ is the action of $a^{-1}$. On each orbit of length $L$, number the points $0,\dots,L-1$ along~$\tau$ and mark position~$0$ and every position $iT$ with $iT+T\le L$. Each orbit of length less than $T$ contributes one marked point, and on longer orbits each marked point is followed by $T$ points of its own, so there are at most $\beta_{\{a^{-1}\}}(\Omega,T)$ marked points. The distance from any point to the next marked point is less than $2T$.

Let $Q$ have one generator for each marked point and, if $k\ge 2$, one for the arc from each marked point to the next. The map $u$ sends each vertex to the next marked vertex, the edge leaving a marked vertex to the arc starting there, and every other edge to zero. The map $v$ sends a marked vertex to itself and an arc to the sum of its edges. The homotopy sends a vertex to minus the path from it to the next marked vertex, and edges to zero. This domination has rank at most $2\beta_{\{a^{-1}\}}(\Omega,T)$ and norm at most $2T+2$. Compare~\cite[Examples~5.4 and~5.12]{CR}.

(b), (c) Evaluate the maps on $\Omega$ and apply Lemma~\ref{lem:dom}, taking unions of the sets $W$ and sums of the constants~$\kappa$.

(d) The evaluation of each induced complex on $\Omega$ is the evaluation of $R_j$ on $\Omega$ regarded as an $H_j$-set, and the cost is unchanged. Take the direct sum of the dominations over~$j$, with a common set $W$ and the sum of the constants~$\kappa$.

(e) Let $H\subseteq\Gamma$ have finite index, let $\mathcal T$ be a set of representatives of the right cosets of~$H$, and let $m$ be the index of the normal core of~$H$. Restrict a cheap partial resolution $C$ of $\Gamma$ to~$H$. Its evaluation on a finite $H$-set $\Omega$ is the evaluation of $C$ on the induced $\Gamma$-set $\Gamma\times_H\Omega$, which has $\abs{\mathcal T}\abs{\Omega}$ points. Let $W'=\{t\gamma^m t^{-1}:\gamma\in W,\ t\in\mathcal T\}\subseteq H$. If $\gamma^j$ fixes the point of $\Gamma\times_H\Omega$ represented by $(t,\omega)$, with $0<j<T$, then so does $\gamma^{mj}$, and hence $(t\gamma^mt^{-1})^j$ fixes~$\omega$. Therefore $\beta_W(\Gamma\times_H\Omega,T)\le\abs{\mathcal T}(\abs{W}+1)\,\beta_{W'}(\Omega,T)$.
\end{proof}

By (b) and the comparison of resolutions, cheapness below degree~$k$ does not depend on the choice of partial resolution.

\subsection{The combination theorem}

\begin{proposition}\label{prop:comb}
Let $\Gamma$ be of type $\FP$, let $k\ge 0$, and let $X$ be a $(k-2)$-acyclic $\Gamma$-complex, with no restriction on the number of orbits of cells. Suppose that for every cell $\sigma$ of degree $0\le i<k$ the stabilizer $\Gamma_\sigma$ is cheap below degree $k-i$. Then $\Gamma$ is cheap below degree~$k$.
\end{proposition}

\begin{proof}
Choose a finite partial resolution $C$ of $\Gamma$ of length~$k$. Since $X$ is $(k-2)$-acyclic, there is a chain map $f\colon C\to X$ defined in degrees below~$k$. The images of the finitely many orbit representatives of $C$ involve finitely many cells of~$X$. Taking their orbits and, inductively downwards, the orbits of the cells in their boundaries, we obtain a subcomplex $X'\subseteq X$ with finitely many orbits through which $f$ factors. The subcomplex $X'$ need not be acyclic.

For one cell $\sigma$ in each orbit of $X'$ of degree $i<k$, take a partial resolution $R_\sigma$ of $\Gamma_\sigma$ witnessing cheapness and truncate it to length $k-i$. The construction of Lemma~\ref{lem:repl} for length~$k$, applied to these resolutions and stopped after the $(k-1)$-skeleton of~$X'$, gives a free complex $Y$ and a map $q\colon Y\to X'$ that is surjective below degree~$k$ with $(k-1)$-acyclic kernel. The sum of the induced resolutions of the cells of degree~$i$ is cheap below degree $k-1$ once its degrees are shifted by $i-1$, by Lemma~\ref{lem:perm}(d). Hence by Lemma~\ref{lem:perm}(c) each cone in the construction, and so~$Y$, is cheap below degree~$k$.

Lift $f$ through $q$ to a map $f_1\colon C\to Y$ defined below degree~$k$. Choose a chain map $g\colon Y\to C$ defined up to degree~$k$. Then $gf_1$ is homotopic to the identity of $C$ in degrees below~$k$, and Lemma~\ref{lem:perm}(b) shows that $C$ is cheap below degree~$k$.
\end{proof}

The hypothesis that $\Gamma$ is of type $\FP$ supplies the finite complex $C$ that selects the relevant finitely many orbits of~$X$. The acyclicity of the whole of $X$ is used only to produce~$f$. The same device, a map from a finite-type free resolution into a complex with infinitely many orbits whose image lies in a subcomplex with finitely many orbits, appears in the proof of~\cite[Theorem~303.1]{OAI1}, where it gives a surjection from the equivariant homology of the subcomplex onto group homology.

In the applications, $X$ is the augmented chain complex of the order complex of a poset $P$ on which $\Gamma$ acts by order automorphisms. Its cells of degree~$i$ are the strictly increasing chains $x_0<\dots<x_i$ in~$P$, and the stabilizer of a chain is the intersection of the stabilizers of its members. We call $P$ \emph{$k$-acyclic} if this complex is.

\begin{proposition}\label{prop:poset}
Let $\Gamma$ be of type $\FP$, let $N\trianglelefteq\Gamma$, and let $1\le a\le w$. Suppose $\Gamma$ acts on an $(a-2)$-acyclic poset $P$ on which $N$ acts trivially, that the stabilizer of every chain with $i+1$ members has weight $w-i$ for $0\le i<a$, and that $N$ has weight $w-a$. Then $\Gamma$ has weight~$w$.
\end{proposition}

\begin{proof}
Truncate the chain complex of $P$ above degree $a-1$. The result is $(a-2)$-acyclic and $N$ acts trivially on it. Continue it upwards, one degree at a time, by attaching along every cycle of the top degree an orbit of cells with stabilizer~$N$. The continued complex is acyclic, and its cells of degree $i\ge a$ have stabilizer~$N$. For $1\le k\le w$ apply Proposition~\ref{prop:comb}: a cell of degree $i<k$ needs a stabilizer cheap below $k-i$, which is available since $k-i\le w-i$, and $k-i\le w-a$ when $i\ge a$.
\end{proof}

With $a=w$ and $N=1$ this is Proposition~\ref{prop:comb} for posets.

\begin{lemma}\label{lem:normal}
Let $\Gamma$ be of type $\FP$.
\begin{enumerate}
\item[(a)] If a normal subgroup $N\trianglelefteq\Gamma$ has weight~$w$, then $\Gamma$ has weight~$w$.
\item[(b)] If $\Gamma$ has an infinite cyclic normal subgroup, then $\Gamma$ has every weight.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Apply Proposition~\ref{prop:comb} to the acyclic complex of all finite sequences in $\Gamma/N$. Every cell has stabilizer~$N$. No finiteness assumption on $\Gamma/N$ is needed, in contrast with~\cite[Corollary~3.9(ii)]{CR}. (b) Combine (a) with Lemma~\ref{lem:perm}(a).
\end{proof}

\subsection{From cheapness to vanishing}

\begin{lemma}\label{lem:tors}
Let $I\subseteq\Z^r$ be a subgroup generated by vectors of norm at most $M$, where $M\ge 1$. Then the torsion subgroup of $\Z^r/I$ has at most $M^r$ elements.
\end{lemma}

\begin{proof}
This is a variant of Gabber's estimate~\cite[Lemma~1 and Proposition~3]{Sou}; compare~\cite[(1.1)]{CR}. Choose a maximal linearly independent subfamily $w_1,\dots,w_s$ of the generators and let $I'\subseteq I$ be its span. The torsion of $\Z^r/I$ is a quotient of that of $\Z^r/I'$. Choose $s$ coordinates on which the $w_j$ have a nonsingular minor~$A$. Projection to these coordinates embeds the saturation of $I'$ modulo $I'$ into the cokernel of~$A$, which has $\abs{\det A}$ elements. Expanding the determinant shows that $\abs{\det A}$ is at most the product of the norms of its columns, hence at most $M^s\le M^r$.
\end{proof}

\begin{lemma}\label{lem:vanish}
If $\Gamma$ is cheap below degree~$k$ and $n<k$, then homology growth of $\Gamma$ vanishes in degrees $j\le n$ in the sense of Definition~\ref{def:vanish}. In particular this holds if $\Gamma$ has weight $n+1$.
\end{lemma}

\begin{proof}
Let $C$ be a partial resolution witnessing cheapness, with data $W,\kappa,e$, and let $N_0$ bound the norm of its differential. Fix a subgroup $\Lambda$ of finite index, $j\le n$ and $T\ge 1$, and let $(Q,\partial_Q,u,v,\eta)$ be a domination of $C_{\Gamma/\Lambda}$ below degree~$k$.

Let $I\subseteq Q$ be generated by the vectors $\partial_Q(b)$ for basis elements $b$ of $Q$ and $u\partial(c)$ for basis elements $c$ of degree $j+1$. For every commutative ring $R$, the map $u$ induces an injection of $H_j(\Lambda;R)=H_j(C_{\Gamma/\Lambda}\otimes R)$ into $(Q/I)\otimes R$. Indeed, $v$ maps each generator of $I$ to a boundary, since $vu\partial c=\partial c-\partial\eta\partial c$. So if $z$ is a $j$-cycle with $uz\in I\otimes R$, then $z=\partial\eta z+vuz$ is a boundary. The comparison with the bar resolution defining group homology is in the modules \lean{Coinv} and \lean{Bridge}.

For a field $K$ this gives $\dim_K H_j(\Lambda;K)\le\operatorname{rk}Q\le\kappa\,\beta_W(\Gamma/\Lambda,T)$. Over $\Z$, the generators of $I$ have norm at most $M_T=(T+1)^e(N_0+1)+1$, so Lemma~\ref{lem:tors} gives $\log\abs{H_j(\Lambda;\Z)_{\tors}}\le\kappa\,\beta_W(\Gamma/\Lambda,T)\log M_T$. Taking $T=1$ gives the finiteness assertions.

Now let $(\Lambda_i)$ be admissible. A coset on a $\langle\gamma\rangle$-orbit of length less than $T$ is fixed by one of $\gamma,\dots,\gamma^{T-1}$, each of infinite order. Hence for fixed $T$ the normalized cost $\beta_W(\Gamma/\Lambda_i,T)/[\Gamma:\Lambda_i]$ tends to $1/T$. Given $\varepsilon>0$, choose $T$ with $\kappa(1+\log M_T)/T<\varepsilon/2$, which is possible because $\log M_T$ grows logarithmically in~$T$. For large $i$ both $t_j(\Lambda_i)$ and $b_j(\Lambda_i;K)$, for all fields $K$ simultaneously, are then less than~$\varepsilon$. Compare~\cite[Theorem~10.20]{ABFG} and~\cite[Lemma~5.13]{CR}.
\end{proof}

\section{Acyclicity of complexes of subspaces}\label{sec:acyc}

We work with the augmented simplicial chain complex of an abstract simplicial complex, with integer coefficients. As before, $k$-acyclic means that reduced homology vanishes in degrees at most~$k$, so that $(-1)$-acyclic means nonempty and the condition is vacuous for $k\le -2$.

\subsection{Attaching and removing vertices}

\begin{lemma}\label{lem:attach}
Let $\Delta$ be a simplicial complex and $k$ an integer.
\begin{enumerate}
\item[(a)] Let $Y$ be a set of vertices. If the full subcomplex $\Delta[Y]$ spanned by $Y$ is $k$-acyclic and, for every nonempty simplex $\sigma$ with no vertex in~$Y$, the part $\lk(\sigma)[Y]$ of its link spanned by $Y$ is $(k-\abs{\sigma})$-acyclic, then $\Delta$ is $k$-acyclic.
\item[(b)] Let $A$ be a set of pairwise nonadjacent vertices. If $\Delta$ without $A$ is $k$-acyclic and $\lk(x)$ is $(k-1)$-acyclic for each $x\in A$, then $\Delta$ is $k$-acyclic.
\item[(c)] Let $A$ be a set of pairwise nonadjacent vertices. If $\Delta$ is $(k+1)$-acyclic and $\lk(x)$ is $k$-acyclic for each $x\in A$, then $\Delta$ without $A$ is $k$-acyclic.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $c$ be an $i$-chain whose boundary avoids a vertex~$x$, and write $c=x*c'+c''$ with $c''$ avoiding~$x$. Then $c'$ is an $(i-1)$-cycle in $\lk(x)$. If $c'=\partial e$ in $\lk(x)$, replacing $x*c'$ by $\pm e$ changes $c$ by a boundary and removes~$x$. For a single vertex this gives (b), by pushing a cycle off~$x$, and (c), by pushing a filling off~$x$. Since chains are finite, (c) follows by clearing the vertices of $A$ one at a time.

For (a) we induct on~$k$. It suffices to treat the full subcomplex on $Y$ together with finitely many further vertices, which we add one at a time. When $x$ is added, its link in the subcomplex built so far satisfies the hypotheses of (a) with $k-1$ in place of~$k$, because the link of $\sigma$ inside $\lk(x)$ is $\lk(\sigma\cup\{x\})$. Part (b) is the special case of (a) in which every such $\sigma$ is a vertex.
\end{proof}

For a poset, the link of an element $x$ is the poset of elements strictly comparable with~$x$, and an antichain is a set of pairwise nonadjacent vertices. A poset with an element comparable to all others is a cone and hence acyclic. More generally, if $f\colon Y\to Y$ is an order-preserving self-map of a poset with $x\le f(x)$ and $o\le f(x)$ for a fixed $o\in Y$ and all $x\in Y$, then $Y$ is acyclic. In the formalization this and the invariance of acyclicity under barycentric subdivision are proved with acyclic carriers (modules \lean{Carrier} and \lean{Conical}).

\subsection{Subspace posets and rank selection}

Let $V$ be a finite-dimensional vector space over a division ring. For subspaces $A\subseteq B$ and a set $R$ of integers strictly between $\dim A$ and $\dim B$, let $(A,B)_R$ be the poset of subspaces $W$ with $A\subsetneq W\subsetneq B$ and $\dim W\in R$, and let $(A,B)$ be the poset of all subspaces strictly between $A$ and~$B$.

\begin{lemma}\label{lem:sel}
The poset $(A,B)_R$ is $(\abs{R}-2)$-acyclic. In particular the poset of proper nonzero subspaces of an $m$-dimensional space is $(m-3)$-acyclic.
\end{lemma}

The second statement is the homological form of the Solomon--Tits theorem~\cite{Sol}, which we know through later accounts such as~\cite[Section~8.5.1]{BS73} and~\cite[Section~6.2]{PW}; see also~\cite[Section~4.12]{AB}, known to us from its table of contents and citing works. The first is an instance of the theorem that rank selection preserves the Cohen--Macaulay property~\cite[Theorem~6.4]{Bac}.

\begin{proof}
To handle joins without the K\"unneth formula we prove a stronger statement. A \emph{context} for $(A,B)$ is a set $\mathcal T$ of subspaces, each contained in $A$ or containing~$B$. We claim: if $\mathcal T$ is a $b$-acyclic context for $(A,B)$, where $b\ge -2$, then $(A,B)_R\cup\mathcal T$ is $(b+\abs{R})$-acyclic. The lemma is the case of the empty context with $b=-2$. We induct on $n=\dim B-\dim A$.

\emph{The full interval.} Let $R$ contain all $n-1$ admissible dimensions, with $n\ge 2$. Fix $L$ with $A\subsetneq L\subsetneq B$ and $\dim L=\dim A+1$, and let $\mathcal N(A,B,L)=\{W: A\subsetneq W,\ W+L\subsetneq B\}$. We first show that $\mathcal N(A,B,L)\cup\mathcal T$ is acyclic, again by induction on~$n$. The elements containing $L$, together with $\mathcal T$, form a cone with apex~$L$. Add the remaining elements in decreasing order of dimension. When $W\not\supseteq L$ is added, nothing below $W$ in the interval is present, and its link is $\mathcal N(W,B,W+L)\cup\mathcal T$, which is acyclic by induction.

The elements of $(A,B)$ outside $\mathcal N(A,B,L)$ are the complements of $L$ over~$A$. They have dimension $\dim B-1$ and form an antichain. The link of such a $W$ is $(A,W)\cup\mathcal T$, which is $(b+n-2)$-acyclic by induction. Lemma~\ref{lem:attach}(b) gives the claim.

\emph{Rank selection.} Induct on the number of omitted dimensions. Let $d$ be one of them. By induction $(A,B)_{R\cup\{d\}}\cup\mathcal T$ is $(b+\abs{R}+1)$-acyclic. Remove the antichain of subspaces of dimension~$d$. For such a $W$, write $R=R_1\sqcup R_2$ with $R_1$ the part below~$d$. The link of $W$ is $(A,W)_{R_1}\cup(W,B)_{R_2}\cup\mathcal T$. By induction $(W,B)_{R_2}\cup\mathcal T$ is $(b+\abs{R_2})$-acyclic. It is a context for $(A,W)$, so the link is $(b+\abs{R})$-acyclic. Apply Lemma~\ref{lem:attach}(c).
\end{proof}

\subsection{Nondegenerate subspaces}

Now let $V$ carry a hermitian form $h$ over a field of characteristic zero.

\begin{lemma}\label{lem:dgm}
If $h$ is nondegenerate and $\dim V=m$, the poset of proper nonzero nondegenerate subspaces of $V$ is $(m-3)$-acyclic.
\end{lemma}

This is the homological form, in characteristic zero, of the theorem of Devillers, Gramlich and M\"uhlherr~\cite[Main Theorem]{DGM}. Following the strategy of that paper, the induction passes through a wider class of posets.

\begin{proof}
Let $B\subseteq V$ have dimension $m$ and let $\mathcal C$ be a finite set of nondegenerate subspaces $C$ with $B\cap C=0$ and $B+C$ nondegenerate. Call $W$ \emph{good} if $W+C$ is nondegenerate for all $C\in\mathcal C$, and let $\Phi(B,\mathcal C)$ be the poset of good $W$ with $0\subsetneq W\subsetneq B$. We show by induction on $m$ that $\Phi(B,\mathcal C)$ is $(m-3)$-acyclic. The lemma is the case $B=V$, $\mathcal C=\{0\}$.

\emph{Generic lines.} Given finitely many good $W\subsetneq B$, there is a line $L\subseteq B$ such that $W+L$ is good for each of them. For a nondegenerate subspace $U$ let $\pi_U$ be the projection onto $U^\perp$ along~$U$. If $\pi_U x$ is anisotropic, then $U+\langle x\rangle$ is nondegenerate. For $U=W+C$ some $x\in B$ has this property, because $(B+C)\cap U^\perp$ is a nonzero nondegenerate subspace and so contains an anisotropic vector, which has the same image under $\pi_U$ as a vector of~$B$. Along a line $x+ty$, $t\in\N$, on which the condition holds somewhere, it fails for at most two values of~$t$. Adding the conditions one at a time yields a common solution.

\emph{Induction.} Let $m\ge 2$. A cycle involves finitely many vertices. Choose a line $L\subseteq B$ such that $L$ is good and $W+L$ is good for each of these vertices of dimension at most $m-2$. Let $Y=\{W\in\Phi(B,\mathcal C): W+L\in\Phi(B,\mathcal C)\}$. The map $W\mapsto W+L$ shows that $Y$ is acyclic. Attach the good hyperplanes $H$ of $B$ not containing~$L$. Every vertex of the cycle now lies in the resulting subposet. The link of $H$ in $Y$ is $\Phi(H,\mathcal C')$ with $\mathcal C'=\mathcal C\cup\{C+L:C\in\mathcal C\}$. The family $\mathcal C'$ satisfies the hypotheses for~$H$, since $H+(C+L)=B+C$ and $C+L$ is nondegenerate. By induction the link is $(m-4)$-acyclic, and Lemma~\ref{lem:attach}(b) applies.
\end{proof}

\subsection{Orthogonal frames of indefinite planes}

Suppose now that $V$ carries an anisotropic form and that each subspace $U$ has a signature $(p(U),q(U))$ with $p(U)+q(U)=\dim U$, additive on orthogonal sums, such that $U$ contains a line of signature $(1,0)$ if $p(U)>0$ and one of signature $(0,1)$ if $q(U)>0$. Let $\cF(U)$ be the simplicial complex whose simplices are the finite sets of pairwise orthogonal subspaces of $U$ of signature $(1,1)$. Its one-skeleton is a variant of the orthogonality graph of~\cite[Section~6.1]{AGN}. For related complexes of orthogonal frames see~\cite[Corollary~1.8]{Vog} and~\cite[Section~6.3]{PW}.

\begin{lemma}\label{lem:planes}
Let $k\ge -1$. If $p(U)\ge 2k+3$, $q(U)\ge 2k+3$ and $p(U)+q(U)\ge 4k+7$, then $\cF(U)$ is $k$-acyclic. Consequently, if $w\ge 2$ and $p(U),q(U)\ge 2w$, the poset of nonempty simplices of $\cF(U)$ is $(w-2)$-acyclic.
\end{lemma}

\begin{proof}
We induct on $\dim U$. For $k=-1$ the complex is nonempty. Let $k\ge 0$ and, exchanging the two indices if necessary, assume $p=p(U)\ge q=q(U)$. Then $p\ge 2k+4$. Choose a positive line $L\subseteq U$ and a negative line $L'\subseteq U\cap L^\perp$, and put $e=L+L'$.

The span $\langle\sigma\rangle$ of a simplex with $t$ vertices has signature $(t,t)$. Adding a line to a subspace raises its dimension by at most one and lowers neither index. We use the following estimate. If $t\ge 1$ and $T\subseteq U$ satisfies $t\le p(T)\le t+2$, $t\le q(T)\le t+1$ and $\dim T\le 2t+2$, then $\cF(U\cap T^\perp)$ is $(k-t)$-acyclic. Indeed $U'=U\cap T^\perp$ has $p(U')\ge p-t-2\ge 2(k-t)+3$, $q(U')\ge q-t-1\ge 2(k-t)+3$ and $\dim U'\ge\dim U-2t-2\ge 4(k-t)+7$, so the induction hypothesis applies when $k-t\ge -1$.

Let $Y_0$ consist of $e$ and the vertices in $e^\perp$, and let $Y_1$ consist of $e$ and the vertices in $L^\perp$. The complex $\cF(U)[Y_0]$ is a cone with apex~$e$.

First pass from $Y_0$ to $Y_1$ by Lemma~\ref{lem:attach}(a). For a simplex $\sigma$ with $t$ vertices in $Y_1\setminus Y_0$, the vertex $e$ is not in its link, so $\lk(\sigma)[Y_0]=\cF(U\cap T^\perp)$ with $T=L+(\langle\sigma\rangle+L')$. Here $\langle\sigma\rangle+L'$ lies in $L^\perp$ and has dimension at most $2t+1$, so $p(T)\le t+2$, $q(T)\le t+1$ and $\dim T\le 2t+2$.

Then pass from $Y_1$ to all of $\cF(U)$. For a simplex $\sigma$ with $t$ vertices outside $Y_1$, again $e$ is not in its link, and $\lk(\sigma)[Y_1]=\cF(U\cap T^\perp)$ with $T=\langle\sigma\rangle+L$, which has dimension at most $2t+1$.

The consequence follows with $k=w-2$, since the poset of nonempty simplices has the barycentric subdivision as its order complex.
\end{proof}

\section{Proof of Theorem~\ref{thm:A}}\label{sec:A}

Throughout this section $(V,h)$, $S$ and $\Gamma$ satisfy the hypotheses of Theorem~\ref{thm:A}. Let $\sigma$ be the nontrivial automorphism of $E/F$, which is the restriction of~$\iota$.

\begin{definition}\label{def:block}
A \emph{family of blocks} is a set $\mathcal B$ of pairwise orthogonal nondegenerate subspaces of~$V$, together with a nondegenerate subspace $Z$ orthogonal to all of them. The associated \emph{block group} $\Gamma(\mathcal B,Z)$ consists of the elements of $\Gamma$ that preserve each member of $\mathcal B$ and fix $Z$ pointwise.
\end{definition}

In particular $\Gamma(\emptyset,0)=\Gamma$. Section~\ref{sec:fp} shows that the block groups used below are of type $\FP$.

\begin{lemma}\label{lem:sunit}
Let $K$ be a number field and $\sigma$ an automorphism of $K$ of order two.
\begin{enumerate}
\item[(a)] If $\sigma$ moves some archimedean place of~$K$, there is a unit $z\in\mathcal O_K^\times$ of infinite order with $z\,\sigma(z)=1$.
\item[(b)] If $\sigma$ moves a finite place $\mathfrak p$ of~$K$, there is $z\in K^\times$ of infinite order with $z\,\sigma(z)=1$ that is a unit at every finite place other than $\mathfrak p$ and $\sigma\mathfrak p$.
\end{enumerate}
\end{lemma}

\begin{proof}
In both cases take $z=x/\sigma(x)$. (a) By Dirichlet's unit theorem there is a unit $x$ with $\abs{x}_w>1$ at the given place $w$ and $\abs{x}_{w'}<1$ at all other archimedean places. Then $\abs{z}_w>1$. Compare~\cite[Lemma~37]{AGN}. (b) Since the class group is finite, some positive power of $\mathfrak p$ is generated by an element~$x$. Then $x$ lies in no other prime, and $z$ has positive valuation at~$\mathfrak p$.
\end{proof}

If a place $v\in S$ splits in~$E$, then $F_v\otimes_FE$ is the product of the completions of $E$ at two distinct places above~$v$, which $\sigma$ exchanges. Lemma~\ref{lem:sunit} therefore gives $z\in E^\times$ of infinite order with $z\,\sigma(z)=1$ such that $z$ and $z^{-1}$ are integral at all finite places outside~$S$.

\begin{lemma}\label{lem:torus}
For every proper nonzero nondegenerate subspace $W\subset V$ there is $g\in\Gamma$ of infinite order that acts on $W$ and on $W^\perp$ by scalars in~$E$.
\end{lemma}

\begin{proof}
Let $a=\dim W$ and let $\varphi(y)$ act by $y^{m-a}$ on $W$ and by $y^{-a}$ on $W^\perp$, for $y\in E^\times$. These are the tori of~\cite[Section~6.2]{AGN}, where the case $a=1$ appears, up to inversion, as the element $\operatorname{diag}(u^{1-n},u,\dots,u)$ shared by the tori of two bases with a common vector. If $y\,\sigma(y)=1$, then $\varphi(y)$ is an isometry. Under any splitting of $M_m(D)$ the orthogonal projection onto $W$ has rank $da$, so the reduced norm of $\varphi(y)$ is $y^{da(m-a)}y^{-da(m-a)}=1$.

Let $L$ be a lattice such that $\Gamma$ is commensurable with the stabilizer of $L_S=\mathcal O_{F,S}L$, and let $p,q$ be the orthogonal projections onto $W$ and $W^\perp$. Choose an integer $N\ge 1$ with $Np(L)\subseteq L$ and $Nq(L)\subseteq L$. For the element $z$ found above, some power $z^k$ is congruent to $1$ modulo $N$ in the ring of $S$-integers of~$E$. Writing $\varphi(z^k)=1+(z^{k(m-a)}-1)p+(z^{-ka}-1)q$, we see that $\varphi(z^k)$ stabilizes $L_S$. A further power $g$ lies in~$\Gamma$. It has infinite order because $z$ does and $m-a>0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Let $\mathcal P$ be the poset of proper nonzero nondegenerate subspaces of~$V$. It is $(m-3)$-acyclic: if $h$ is anisotropic, every subspace is nondegenerate and Lemma~\ref{lem:sel} applies, and otherwise $d=1$ and Lemma~\ref{lem:dgm} applies.

Let $W_0\subsetneq\dots\subsetneq W_i$ be a flag in $\mathcal P$ and put $W_{-1}=0$, $W_{i+1}=V$. The subspaces $W_r\cap W_{r-1}^\perp$ form an orthogonal decomposition of $V$ into nondegenerate blocks, and the stabilizer $\Gamma_f$ of the flag is the block group of this family with $Z=0$. It is of type $\FP$ by Proposition~\ref{prop:fpaniso} or Proposition~\ref{prop:fpiso}, as is $\Gamma$ itself. The element $g$ that Lemma~\ref{lem:torus} provides for $W_0$ preserves every $W_r=W_0\oplus(W_r\cap W_0^\perp)$ and commutes with every element of $\Gamma_f$. By Lemma~\ref{lem:normal}(b), $\Gamma_f$ has every weight.

Proposition~\ref{prop:poset} with $N=1$ and $a=w=m-1$ shows that $\Gamma$ has weight $m-1$, and Lemma~\ref{lem:vanish} concludes.
\end{proof}

\section{Proof of Theorem~\ref{thm:B}}\label{sec:B}

In this section $h$ is an anisotropic form of one of the types (O), (U), (C), (D), and $\Gamma$ is an $S$-arithmetic subgroup of $G(F)$. Every subspace of $V$ is nondegenerate and has an orthogonal basis. For a subspace $U$ let $\Gamma_U$ be the group of elements of $\Gamma$ acting trivially on $U^\perp$. For a finite set $\mathcal B$ of pairwise orthogonal subspaces write $\Gamma_{\mathcal B}=\Gamma(\mathcal B,(\sum_{b\in\mathcal B}b)^\perp)$, so that $\Gamma_{\{U\}}=\Gamma_U$ and $\Gamma_{\{V\}}=\Gamma$. By Proposition~\ref{prop:fpaniso} all these groups are of type $\FP$.

For a place $v$ and a subspace $U$, the weight $w_v(U)$ is computed by the rules of Table~\ref{tab:weights} with $U$ in place of~$V$.

\subsection{Signatures}

Consider a real place $v$ in type (O), or in types (U) and (C) when $D_v$ is a division algebra. In all three cases $x+\iota(x)$ and $\iota(x)x$ lie in $F$ for every $x\in D$, so the values $h(x,x)$ lie in~$F$. Moreover the norm $\iota(c)c$ of every $c\ne 0$ is positive at~$v$: otherwise the element $c-\iota(c)$, which is not in~$F$, would have a square in $F$ that is positive at~$v$, and $D_v$ would have a zero divisor. Hence the sign of $h(x,x)$ at $v$ depends only on the line spanned by~$x$. Splitting off the lines of an orthogonal basis, we write every subspace $U$ as an orthogonal sum of a positive definite and a negative definite subspace. A positive definite and a negative definite subspace meet trivially, so the dimensions $(p(U),q(U))$ of these summands are the largest dimensions of definite subspaces of each sign. They satisfy the hypotheses made before Lemma~\ref{lem:planes} and are invariant under isometries. Put $\rho(U)=\min(p(U),q(U))$.

\subsection{Elements of infinite order}

\begin{lemma}\label{lem:emb}
Let $K$ be a number field containing $F$ with an automorphism $\sigma$ of order two, and let $\iota_K$ be an $F$-linear embedding of $K$ into the endomorphism algebra of a nonzero subspace $W\subseteq U$. Suppose that the adjoint of $\iota_K(y)$ is $\iota_K(\sigma y)$ and that some invertible $D$-linear endomorphism of $V$ conjugates each $\iota_K(y)$, extended by zero on $W^\perp$, into $\iota_K(\sigma y)$. If there is $z\in K^\times$ of infinite order with $z\,\sigma(z)=1$ such that $z$ and $z^{-1}$ are integral at all finite places of $K$ not lying above~$S$, then $\Gamma_U$ contains an element of infinite order.
\end{lemma}

\begin{proof}
Let $g(z)$ act by $\iota_K(z)$ on $W$ and trivially on $W^\perp$. This is an isometry. Since $g(z)$ is conjugate to its inverse $g(\sigma z)$, its reduced norm squares to one, and $g(z^2)\in G(F)$. Choose $N\ge 1$ such that $N\iota_K(\mathcal O_K)$ preserves a lattice $L$ attached to~$\Gamma$. As in the proof of Lemma~\ref{lem:torus}, some even power of $g(z)$ stabilizes $L_S$ and a further power lies in~$\Gamma$.
\end{proof}

The main source of such embeddings is the following. Let $A\ne 0$ be a skew-adjoint endomorphism of $V$ with image in $U$ and $A^3=cA$ for some $c\in F^\times$, and suppose an invertible endomorphism anticommutes with~$A$. Then $c^{-1}A^2$ is the orthogonal projection onto the image of~$A$. The scalar $c$ is not a square in~$F$, for if $c=r^2$ the endomorphism $B=rc^{-1}A^2+A$ would satisfy $B^*B=0$, so its image would be isotropic. Thus $A$ embeds $K=F(\sqrt c)$ as in Lemma~\ref{lem:emb}. If $c$ is a square in $F_v$ for some $v\in S$, then $v$ splits in~$K$, Lemma~\ref{lem:sunit} supplies a suitable~$z$, and $\Gamma_U$ contains an element of infinite order.

\begin{lemma}\label{lem:inf}
If $v\in S$ and $w_v(U)\ge 1$, then $\Gamma_U$ contains an element of infinite order.
\end{lemma}

\begin{proof}
In types (O), (U) and (C), two nonzero orthogonal vectors $x,y\in U$ with $a=h(x,x)$ and $b=h(y,y)$ give the skew-adjoint endomorphism $A$ sending $x$ to $ya$, $y$ to $-xb$ and $\langle x,y\rangle^\perp$ to zero. It satisfies $A^3=cA$ with $c=-ab$, and the reflection in $y$ anticommutes with it.

\emph{Signature cases.} Choose orthogonal $x,y\in U$ with $a>0>b$ at~$v$. Then $c>0$.

\emph{Type (O) at a complex place.} Any two orthogonal nonzero vectors will do.

\emph{Types (O) and (U) at a finite place.} Choose a nonzero $x\in U$ and four nonzero vectors $y_1,\dots,y_4\in U\cap x^\perp$ that are pairwise orthogonal for the trace form $h(y,y')+h(y',y)$. In type (O) these are members of an orthogonal basis. In type (U) take $y_0,y_0\delta,y_0',y_0'\delta$ for two further members $y_0,y_0'$ of an orthogonal basis and a nonzero $\delta\in E$ with $\iota(\delta)=-\delta$. The quadratic form $\langle a,b_1,\dots,b_4\rangle$ with $b_i=h(y_i,y_i)$ is isotropic over $F_v$~\cite[Claim~6.1]{PR}, so $\langle b_1,\dots,b_4\rangle$ represents $-a$ over $F_v$ and $-a\langle b_1,\dots,b_4\rangle$ represents the square~$a^2$. Nonzero squares are open in $F_v$ and $F$ is dense, so there are $s_i\in F$ such that for $y=\sum_i s_iy_i$ the element $-a\,h(y,y)$ is a nonzero square in $F_v$.

\emph{Type (C) with $D_v$ split.} Here the norm form of $D$ is isotropic over $F_v$. Choose a pure quaternion $u$ whose square $c$ is a square in $F_v$: any pure quaternion if $v$ is complex, one with positive square in a quaternion basis if $v$ is real, and at a finite place one found by the approximation argument just used, applied to the norm form $\langle 1,-c_1,-c_2,-c_3\rangle$. For a nonzero $x\in U$, let $A$ send $x$ to $xu$ and vanish on $x^\perp$. It is skew-adjoint with $A^3=cA$. The endomorphism sending $x$ to $xu'$ and fixing $x^\perp$, for a nonzero quaternion $u'$ anticommuting with~$u$, anticommutes with~$A$.

\emph{Type (D).} Choose nonzero orthogonal $x,y\in U$ and put $a=h(x,x)$, $b=h(y,y)$, which are pure quaternions. We arrange that $\gamma=ba\notin F$: if $ba\in F$, replace $y$ by $y(1+\delta)$ for a nonzero pure quaternion $\delta$ anticommuting with~$a$. Let $t$ and $n$ be the trace and norm of~$\gamma$. Since $D_v$ is a division algebra, $t^2-4n<0$ at~$v$. The endomorphism $A$ sending $x$ to $ya$, $y$ to $xb$ and $\langle x,y\rangle^\perp$ to zero is skew-adjoint, and $A^2x=x\gamma$. On the plane $\langle x,y\rangle$ it satisfies $A^4-tA^2+n=0$. Let $K_0$ be the quadratic field generated by a root $\theta_0$ of $X^2-tX+n$. As before, anisotropy implies that $\theta_0$ is not a square in~$K_0$. So $A$ embeds the quartic field $K=K_0(\theta)$, $\theta^2=\theta_0$, the adjoint is the automorphism $\sigma$ sending $\theta$ to $-\theta$, and the reflection in $y$ realizes~$\sigma$. Under a complex embedding of $K$ above~$v$, the image of $\theta$ has nonzero real part, because its square is not real. Hence $1+\theta$ and $1-\theta$ have different absolute values, $\sigma$ moves the corresponding place of~$K$, and Lemmas~\ref{lem:sunit}(a) and~\ref{lem:emb} apply.
\end{proof}

\subsection{Recursion over orthogonal decompositions}

\begin{lemma}\label{lem:succ}
Let $H$ be a group of type $\FP$, let $N\trianglelefteq H$ be of type $\FP$ and of weight~$w$, and suppose some $g\in H$ of infinite order commutes with~$N$. Then $H$ has weight $w+1$.
\end{lemma}

\begin{proof}
The group $\langle g\rangle N$ is an extension of $N$ by a cyclic group, hence of type $\FP$ by Lemma~\ref{lem:fp}, and has every weight by Lemma~\ref{lem:normal}(b). Apply Proposition~\ref{prop:poset} with $a=1$ to the nonempty discrete poset $H/\langle g\rangle N$.
\end{proof}

\begin{proposition}\label{prop:rec}
Let $w$ assign a nonnegative integer to each subspace of~$V$, with $w(0)=0$, and suppose $\Gamma_U$ contains an element of infinite order whenever $w(U)\ge 1$. Suppose that for each $U$ with $w(U)\ge 2$ there is a $(w(U)-2)$-acyclic poset $P(U)$ on which the stabilizer of $U$ in $G(F)$ acts, trivially for elements fixing $U$ pointwise, and that each chain in $P(U)$ with at most $w(U)$ members determines an orthogonal decomposition $\mathcal C$ of $U$ into proper nonzero subspaces such that $\sum_{c\in\mathcal C}w(c)\ge w(U)$, the elements stabilizing $U$ and the chain permute~$\mathcal C$, and every element of $G(F)$ preserving each member of $\mathcal C$ stabilizes the chain. Then for every finite set $\mathcal B$ of pairwise orthogonal subspaces, $\Gamma_{\mathcal B}$ has weight $\sum_{b\in\mathcal B}w(b)$. In particular $\Gamma$ has weight $w(V)$.
\end{proposition}

\begin{proof}
We induct on $\sum_{b\in\mathcal B}(\dim b)^2$. If all weights vanish there is nothing to prove. Otherwise choose $U\in\mathcal B$ with $w(U)\ge 1$, put $\mathcal B'=\mathcal B\setminus\{U\}$, $w'=\sum_{b\in\mathcal B'}w(b)$ and $N=\Gamma_{\mathcal B'}$. Then $N$ is normal in $\Gamma_{\mathcal B}$, fixes $U$ pointwise, and has weight $w'$ by induction.

If $w(U)=1$, an element of infinite order in $\Gamma_U$ lies in $\Gamma_{\mathcal B}$ and commutes with~$N$, and Lemma~\ref{lem:succ} applies.

If $w(U)\ge 2$, apply Proposition~\ref{prop:poset} to the action of $\Gamma_{\mathcal B}$ on $P(U)$ with $a=w(U)$ and total weight $w(U)+w'$. Consider a chain with decomposition~$\mathcal C$. The group $\Gamma_{\mathcal B'\cup\mathcal C}$ has weight $w'+\sum_{c\in\mathcal C}w(c)\ge w'+w(U)$ by induction, since replacing $U$ by proper subspaces lowers the sum of squared dimensions. It is contained in the stabilizer of the chain, is normal there because the stabilizer permutes~$\mathcal C$, and has finite index there because $\mathcal C$ is finite. By Lemmas~\ref{lem:fp} and~\ref{lem:normal}(a) the stabilizer has weight $w'+w(U)$.
\end{proof}

\subsection{The two instances}

\begin{proposition}\label{prop:unif}
Let $s\ge 1$ and suppose $\Gamma_U$ contains an element of infinite order whenever $\dim U\ge s$. Then $\Gamma$ has weight $\omega_s(\ell)$.
\end{proposition}

\begin{proof}
Give $U$ the weight $\omega_s(\dim U)$, which is positive exactly when $\dim U\ge s$. Call an integer \emph{admissible} if it is congruent to $0$ or $-1$ modulo $s+1$. For $n=\dim U$ and $w=\omega_s(n)\ge 2$, let $R$ be the set of admissible integers strictly between $0$ and~$n$, and let $P(U)=(0,U)_R$. Since $(s+1)w\le n+1$, the set $R$ contains the $w$ distinct integers $s+1$ and $s+(s+1)i$ for $0\le i\le w-2$. By Lemma~\ref{lem:sel}, $P(U)$ is $(w-2)$-acyclic.

For a flag $0=W_{-1}\subsetneq W_0\subsetneq\dots\subsetneq W_i\subsetneq W_{i+1}=U$, let $\mathcal C$ consist of the blocks $W_r\cap W_{r-1}^\perp$. If $a\le b$ and $a$ is admissible, then $a\le (s+1)\omega_s(a)$ and therefore $\omega_s(b)\le\omega_s(a)+\omega_s(b-a)$. Applying this along the flag, with $a=\dim W_r$ and $b=\dim W_{r+1}$, gives $\sum_{c\in\mathcal C}\omega_s(\dim c)\ge\omega_s(n)$. Now apply Proposition~\ref{prop:rec}.
\end{proof}

\begin{proposition}\label{prop:sig}
In the signature cases, if $\Gamma_U$ contains an element of infinite order whenever $\rho(U)\ge 1$, then $\Gamma$ has weight $\omega(\rho(V))$.
\end{proposition}

\begin{proof}
Give $U$ the weight $\omega(\rho(U))$. If $w=\omega(\rho(U))\ge 2$, then $w=\lfloor\rho(U)/2\rfloor$ and $p(U),q(U)\ge 2w$. Let $P(U)$ be the poset of nonempty simplices of $\cF(U)$, which is $(w-2)$-acyclic by Lemma~\ref{lem:planes}. For a chain whose largest simplex $\sigma$ has $t\ge 1$ members, let $\mathcal C$ consist of these members together with $W=U\cap\langle\sigma\rangle^\perp$ if $W\ne 0$. Each plane has weight one and $\rho(W)=\rho(U)-t$, so the total weight is $t+\omega(\rho(U)-t)\ge\lfloor\rho(U)/2\rfloor$. The stabilizer of the chain permutes~$\sigma$, and an element preserving each plane of $\sigma$ fixes the whole chain. Apply Proposition~\ref{prop:rec}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Let $v\in S$ with $w_v\ge 1$. Lemma~\ref{lem:inf} supplies the elements of infinite order. Depending on the row of Table~\ref{tab:weights} that applies to~$v$, Proposition~\ref{prop:unif} or Proposition~\ref{prop:sig} shows that $\Gamma$ has weight $w_v(V)=w_v$. Lemma~\ref{lem:vanish} concludes.
\end{proof}

\section{Finiteness properties}\label{sec:fp}

Arithmetic and $S$-arithmetic subgroups of reductive groups over number fields are of type $\FP$ by theorems of Borel and Serre~\cite[Section~11.1(c)]{BS73}, \cite[Section~6.2]{BS76}. The formalization proves this directly for the block groups of Definition~\ref{def:block}, without symmetric spaces or Bruhat--Tits buildings. This section describes the constructions. The many elementary verifications about lattices, dual lattices and quadratic forms are summarized; they occupy the directories \lean{ReductionTheory}, \lean{AcyclicityTheory}, \lean{FormTheory} and \lean{Shared} of the formalization.

In both cases we first treat the group of all isometries, of arbitrary determinant, that preserve the blocks, fix $Z$ and stabilize an $S$-lattice $L_S$, and then pass to the subgroup of reduced norm one. Commensurability is handled at the end by Lemma~\ref{lem:fp}. We choose a nonzero element $s\in\mathcal O_F$ whose prime divisors are exactly the finite places in~$S$, which exists because the class group is finite. Then $L_S=\bigcup_k s^{-k}L$.

We regard $V$ as a vector space over $\Q$ of dimension~$n$ and identify $L$ with $L_0=\Z^n$. For a nondegenerate symmetric bilinear form $J$ on $\Q^n$ and a lattice $M$, let $M^\sharp=\{x:J(M,x)\subseteq\Z\}$. A positive definite quadratic form $q$ on $\R^n$ has a dual form $q^*$ on covectors. We say that $q$ \emph{dominates} a bilinear form $\beta$ with constant $K$ if $\beta(x,y)^2\le Kq(x)q(y)$. Two forms are \emph{comparable within~$c$} if each is at most $c$ times the other.

\subsection{Coarse combings}

Let $\Delta$ be a group with an increasing exhaustive filtration by finite sets $N_0\subseteq N_1\subseteq\cdots$ such that inverses and products of elements of $N_r$ lie in some $N_{r'}$. The Rips filtration of the bar complex of $\Delta$ has as its $r$-th stage the sequences $(g_0,\dots,g_i)$ with $g_a^{-1}g_b\in N_r$ for all $a,b$. Each stage has finitely many orbits in each degree.

\begin{definition}\label{def:comb}
A \emph{coarse combing} of $\Delta$ is a family of maps $\psi_t\colon\Delta\to\Delta$, $t\in\N$, such that $\psi_0(g)=1$, for each $g$ one has $\psi_t(g)=g$ for all large~$t$, the differences $\psi_t(g)^{-1}\psi_{t+1}(g)$ lie in a fixed $N_r$, and for each $r$ there is $r'$ with $\psi_t(g)^{-1}\psi_t(h)\in N_{r'}$ whenever $g^{-1}h\in N_r$.
\end{definition}

\begin{lemma}\label{lem:comb}
\begin{enumerate}
\item[(a)] A group with a coarse combing is finitely generated and of type $\FP$.
\item[(b)] Coarse combings pass to subgroups of finite index.
\item[(c)] Let $\chi$ be a homomorphism from a group $\Delta$ with a coarse combing to an abelian group, and let $C$ be a central subgroup of $\Delta$ such that $C\cap\ker\chi$ is finite and $\chi(\Delta)/\chi(C)$ is a torsion group. Then $\ker\chi$ has a coarse combing.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The path from $1$ to $g$ writes $g$ as a product of elements of a fixed finite set. A cycle $z$ in the $r$-th stage of the Rips filtration is filled by the sum of the prism homotopies between $\psi_t(z)$ and $\psi_{t+1}(z)$ and a cone on $\psi_0(z)$. This filling lies in a stage depending only on~$r$, so Lemma~\ref{lem:brown} applies.

(b) A coarse combing passes to a subgroup $H$ that admits a retraction $\varrho\colon\Delta\to H$ sending pairs with difference in a finite set to pairs with difference in a finite set. For finite index, take $\varrho(g)=g\,c(g)$ with $c(g)$ a representative of the right coset $Hg$ chosen so that $g\,c(g)\in H$, and $c(g)=1$ for $g\in H$.

(c) Since $\chi(\Delta)$ is finitely generated, $\chi^{-1}(\chi(C))$ has finite index, and by (b) we may assume $\chi(\Delta)=\chi(C)$. Choose $c(a)\in C$ with $\chi(c(a))=a^{-1}$ and $c(1)=1$, and put $\varrho(g)=g\,c(\chi(g))$. The difference $\varrho(g)^{-1}\varrho(h)$ is $g^{-1}h$ times an element of $C$ whose image under $\chi$ is determined by $g^{-1}h$, and the fibres of $\chi|_C$ are finite.
\end{proof}

\subsection{Anisotropic forms}

\begin{proposition}\label{prop:fpaniso}
Let $(V,h)$ be an anisotropic form satisfying the hypotheses of Theorem~\ref{thm:A} or of one of the types of Theorem~\ref{thm:B}, and let $\Gamma$ be an $S$-arithmetic subgroup of $G(F)$. For every family of blocks $(\mathcal B,Z)$ the group $\Gamma(\mathcal B,Z)$ is of type $\FP$.
\end{proposition}

\begin{proof}
Let $\Delta$ be the group of all isometries of $(V,h)$ that preserve each block, fix $Z$ pointwise and stabilize $L_S$.

\emph{Rational data.} Choose a $\Q$-linear functional $\tau$ on $D$ that does not vanish at some value $h(x_0,x_0)$, $x_0\ne 0$ (the case $V=0$ is trivial), and put $J(x,y)=\tau(h(x,y))+\tau(h(y,x))$. The values $J(x,yc)$ for $c\in D$ determine $h(x,y)$. Choose finitely many operators $c_j$ spanning over $\Q$ the right multiplications by elements of $D$ and the orthogonal projections onto the blocks, and finitely many vectors $w_l$ spanning $Z$ over~$D$. Multiplication by $s$ is self-adjoint for $J$ and commutes with the $c_j$; we include it among the operators. After rescaling, $J$ is integral on $L_0$, the $c_j$ preserve $L_0$ and the $w_l$ lie in~$L_0$. For $x\ne 0$ some $J(x,c_jx)$ is nonzero, since $h$ is anisotropic. The group $\Delta$ is then the group of invertible $\Q$-linear maps $g$ that preserve~$J$, commute with all $c_j$, fix all $w_l$ and satisfy $s^kg(L_0)\subseteq L_0$ and $s^kg^{-1}(L_0)\subseteq L_0$ for some~$k$.

\emph{Good configurations.} Fix an integer $\mu\ne 0$ with $\mu L_0^\sharp\subseteq L_0$. Call a lattice $M$ \emph{good} if $s^kL_0\subseteq M\subseteq s^{-k}L_0$ for some~$k$, $M\subseteq M^\sharp$, $\mu M^\sharp\subseteq M$, $M$ is stable under all $c_j$, and $M$ contains all~$w_l$. Call a positive definite form $q$ \emph{good} with constant $K$ if it dominates $J$ and all forms $J(\,\cdot\,,c_j\,\cdot\,)$, its dual $q^*$ dominates $J^{-1}$, and $q(w_l)\le K$. Two configurations $(M,q)$ and $(M',q')$ are at distance at most $r$ if $s^rM\subseteq M'$, $s^rM'\subseteq M$ and $q,q'$ are comparable within~$4^r$. To $g\in\Delta$ attach the configuration $(gL_0,q_0\circ g^{-1})$, where $q_0$ is the standard form. Only finitely many $g$ give a configuration at bounded distance from that of~$1$.

\emph{Coboundedness.} For fixed $K$ there is $r$ such that every good configuration is at distance at most $r$ from one attached to some $g\in\Delta$. Indeed, for $0\ne x\in M$ some $J(x,c_jx)$ is a nonzero integer, so $q(x)\ge K^{-1}$. The covolume of $M$ with respect to $q$ is bounded, because $q^*$ dominates $J^{-1}$ and the determinant of $J$ on $M$ is bounded by a power of~$\abs{\mu}$. A lattice of bounded covolume without short vectors contains $n$ linearly independent vectors of bounded length: applying Minkowski's theorem to a box stretched in a direction normal to a given hyperplane produces a vector of bounded length outside that hyperplane. In such a frame $B$ of $M$ record the Gram matrices of $J$ and of the forms $J(\,\cdot\,,c_j\,\cdot\,)$, the pairings of $B$ with the~$w_l$, and the position of $M$ between the lattice spanned by $B$ and a fixed multiple of it. These data take finitely many values. If $(M,B)$ and $(M',B')$ have the same data, the map carrying $B$ to $B'$ lies in $\Delta$ and carries $M$ to~$M'$. Moreover $q$ is comparable within a bounded factor with the form for which $B$ is orthonormal, the lower bound coming from the Gram matrix of~$J$. Choosing one representative in each class gives the claim.

\emph{Clamping.} For $t\in\N$ replace $M$ by $M_t=(M+s^tL_0)\cap s^{-t}L_0$. This lattice is good, because $s$ is self-adjoint and duality exchanges sums and intersections. Diagonalize $q$ with respect to $q_0$ and replace each eigenvalue $\lambda$ by its nearest point in $[4^{-t},4^t]$, obtaining~$q_t$. If $q_0$ and $q$ dominate a bilinear form with constant~$K$, then $q_t$ dominates it with constant $n^2K$, by an entrywise estimate in the eigenbasis. The clamped configurations move by bounded steps, start at $(L_0,q_0)$, eventually equal $(M,q)$, and depend coarsely Lipschitz on $(M,q)$. Clamping the configuration of $g$ and choosing a nearby group element by coboundedness gives a coarse combing of~$\Delta$.

\emph{Reduced norm one.} Let $\chi$ record the reduced norms of an element of $\Delta$ computed through all splittings, and let $C$ be the group of elements of $\Delta$ acting on $Z^\perp$ by a scalar in the center $E$ of~$D$. It is central. Assume $r=\dim Z^\perp\ge 1$. An element of $C$ with scalar $z$ has reduced norm $z^{dr}$, so $C\cap\ker\chi$ is finite. For $g\in\Delta$ let $\delta$ be its determinant over~$E$. Then $\delta$ is the $d$-th power of the reduced norm, it satisfies $\delta\,\iota(\delta)=1$, and it is a unit in the ring of $S$-integers of~$E$. As in the proof of Lemma~\ref{lem:torus}, some power $\delta^k$ acts on $Z^\perp$ as an element of~$C$, whose reduced norm is $\chi(g)^{d\cdot k\cdot dr}$. Lemma~\ref{lem:comb} shows that $\ker\chi$, the block group of the stabilizer of $L_S$, is of type $\FP$.
\end{proof}

\subsection{Isotropic forms}

\begin{proposition}\label{prop:fpiso}
Let $(V,h)$, $S$ and $\Gamma$ satisfy the hypotheses of Theorem~\ref{thm:A}, with $h$ isotropic. For every family of blocks $(\mathcal B,0)$ the group $\Gamma(\mathcal B,0)$ is of type $\FP$.
\end{proposition}

Here $D=E$. Let $U_{\mathcal B}$ be the group of all isometries of $(V,h)$ preserving each block. Let $J$ be an integer multiple of $\operatorname{Tr}_{E/\Q}\circ h$, and let $\mathcal A$ be the commutative algebra of operators, isomorphic to a product of copies of~$E$, acting by a scalar on each block and on the orthogonal complement of their sum. The $J$-adjoint on $\mathcal A$ is $\sigma$ in each factor. Choose finitely many generators $c_j$ of $\mathcal A$ over $\Q$ preserving~$L_0$. Then $U_{\mathcal B}$ is the group of isometries of $J$ commuting with~$\mathcal A$. Good lattices are defined as before, without the conditions involving $s$ and the~$w_l$. A form $q$ is \emph{thick} for $M$ with constant $K$ if it satisfies the domination conditions of the previous proof and $Kq(x)^2\ge 1$ for all $0\ne x\in M$.

We identify positive definite forms with their Gram matrices. Let $(p_i)$ be the primitive idempotents of $\mathcal A\otimes_\Q\mathbb C$ and put $G_0=\sum_i p_i^*p_i$, where $p_i^*$ is the conjugate transpose. This is a real positive definite form whose adjoint preserves $\mathcal A_{\R}=\mathcal A\otimes\R$, and $(G_0^{-1}J)^2$ commutes with~$\mathcal A$. Call a positive definite form $G$ \emph{compatible} if $G_0^{-1}G$ commutes with~$\mathcal A$. The compatible forms make up a convex cone on which $U_{\mathcal B}$ acts linearly. They have the same adjoints on $\mathcal A$ as~$G_0$, and there is $C\ge 1$ with $G(c_jx)\le CG(x)$ for all compatible $G$ and all~$j$.

\begin{lemma}\label{lem:thick}
There are a constant $K$ and a map $\Phi$ from the cone of compatible forms to the set of positive definite forms such that each $\Phi(G)$ is thick for $L_0$ with constant~$K$, $\Phi$ is equivariant for the stabilizer of $L_0$ in $U_{\mathcal B}$ up to comparability within~$K$, and each $G$ has a neighbourhood on which the values of $\Phi$ are comparable with $\Phi(G)$ within~$K$. Moreover every good lattice has a form that is thick for it with constant~$K$.
\end{lemma}

\begin{proof}
Replace $G$ by the geometric mean $M$ of $G$ and its $J$-dual $JG^{-1}J$. Then $M$ is compatible, depends continuously on~$G$, and is self-dual, so that $\kappa=M^{-1}J$ is an involution preserving $M$ and $J(x,y)^2\le M(x)M(y)$.

Put $\theta=1/(8C)$ and let $W_k$ be the span of the vectors $c_jx$ with $x\in L_0$ and $M(x)\le\theta/4^k$. For two such generators $u,u'$, the integer $J(u,u')$ has square at most $M(u)M(u')<1$. Hence $W_0\supseteq W_1\supseteq\cdots$ is a decreasing flag of totally isotropic $\mathcal A$-stable subspaces, eventually zero. Let $\Phi(G)$ be the form obtained from $M$ by multiplying, for each~$k$, squared lengths along $W_k$ by $4$ and along $\kappa W_k$ by~$1/4$. It is again self-dual and compatible.

Let $0\ne x\in L_0$. If $x\in W_i\setminus W_{i+1}$, then $\Phi(G)(x)\ge 4^{i+1}M(x)>\theta$. If $x\notin W_0$ and $x$ is $J$-orthogonal to~$W_0$, then $\Phi(G)(x)\ge M(x)>\theta$. Otherwise let $i$ be maximal such that some generator $u$ of $W_i$ has $J(u,x)\ne 0$. Then $1\le M(u)M(x)\le M(x)/(8\cdot 4^i)$ and $\Phi(G)(x)\ge M(x)/4^{i+1}\ge 2$.

If $M'$ is sufficiently close to~$M$, the two flags interleave, $W'_{k+1}\subseteq W_k$ and $W_{k+1}\subseteq W'_k$, and $W_0$ is orthogonal to~$W'_0$. Comparing the explicit formulas for the two pushed forms term by term shows that they are comparable within the factor~$5$. The same construction applied to $G_0$ and an arbitrary good lattice gives the last assertion. The estimates are in the modules \lean{Flag}, \lean{Thick} and \lean{Push}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:fpiso}]
\emph{Archimedean part.} The argument for coboundedness in the proof of Proposition~\ref{prop:fpaniso} applies verbatim to pairs consisting of a good lattice and a thick form. Thus the good lattices fall into finitely many $U_{\mathcal B}$-orbits, and for the stabilizer $\Delta_0$ of $L_0$ in $U_{\mathcal B}$ there is $c$ such that every thick form for $L_0$ is comparable within $c$ with $q_0\circ g^{-1}$ for some $g\in\Delta_0$.

Label each compatible form $G$ by the elements $g\in\Delta_0$ for which $\Phi(G)$ is comparable within $c$ with $q_0\circ g^{-1}$, saturating this relation under the action of~$\Delta_0$. Labels of neighbouring points differ by an element of a fixed finite set. To fill a cycle $z$ in a stage of a Rips filtration of~$\Delta_0$, map its vertices to the orbit of a base point in the convex cone, cone off the image, subdivide barycentrically until all simplices are small, and send each vertex to a label. A homotopy inside the finite set of labels of the convex hull of each simplex of $z$ joins $z$ to the boundary of this filling. Since there are finitely many orbits of simplices in a given stage and degree, the filling lies in a bounded stage. By Lemma~\ref{lem:brown}, $\Delta_0$ is of type $\FP$. The same holds for the stabilizer in $U_{\mathcal B}$ of any lattice.

\emph{Finite places.} Let $\Delta$ be the stabilizer of $L_S$ in~$U_{\mathcal B}$. Consider the family of $\mathcal O_F$-lattices $A$ with $s^kL\subseteq A\subseteq s^{-k}L$ for some~$k$ that are contained in their dual for a fixed multiple of the trace form, contain a fixed multiple of that dual, and are stable under fixed multiples of the scalars in $\mathcal O_E$ and of the block projections. These conditions imply that the members of the family lie in finitely many $U_{\mathcal B}$-orbits. An element of $U_{\mathcal B}$ carrying one member to another lies in~$\Delta$, so $\Delta$ has finitely many orbits on the family, and the stabilizers are of type $\FP$. The family is closed under the clamping $A\mapsto(A+s^tL)\cap s^{-t}L$. Filter the complex of finite sequences in the family by diameter, measured through powers of~$s$. The clamping fills cycles at a bounded stage, and the stabilizer of a sequence has finite index in the stabilizer of a vertex. Lemma~\ref{lem:brown} shows that $\Delta$ is of type $\FP$.

\emph{Determinant one.} Let $N$ be the number of roots of unity in $E$ and let $C$ be the group of $N$-th powers of the scalar matrices in~$\Delta$. It meets $\ker(\det|_\Delta)$ trivially, and as before the image of $C$ has torsion quotient in $\det(\Delta)$. On the finite index subgroup of elements whose determinant lies in $\det(C)$, multiplication by the unique element of $C$ with inverse determinant is a retraction homomorphism onto the kernel. A retract of a group of type $\FP$ is of type $\FP$, by the same inductive construction as in Lemma~\ref{lem:brown}. Cycles of the larger group, which die in one of its finite partial resolutions, are pushed into a subcomplex with finitely many orbits of the bar complex of the retract, on which the larger group acts through the retraction. The kernel is the block group of the stabilizer of~$L_S$.
\end{proof}

\appendix
\section{Correspondence with the Lean formalization}\label{app:lean}

The Lean formalization is available at the commit cited in~\cite{Repo}. It consists of 28,630 lines, in \lean{Challenge.lean}, \lean{Solution.lean} and 107 modules under \lean{HomologyGrowth}, and uses Lean v4.36.0 with the following commits of its dependencies:
\begin{center}
\begin{tabular}{@{}ll@{}}
Mathlib & \lean{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}\\
Tau Ceti & \lean{d91980bdc255e6e50506be147ad9bcb88eb9fcc0}
\end{tabular}
\end{center}
The file \lean{Challenge.lean} contains the definitions and the statement of Theorems~\ref{thm:A} and~\ref{thm:B} and imports only Mathlib. A copy of this file accompanies the paper as an ancillary file, so that the statements are at hand; the full proof is at the cited commit. The proofs are in \lean{Solution.lean} and in the modules under \lean{HomologyGrowth}. The compared theorem \lean{vanishes\_\allowbreak{}homology\_\allowbreak{}growth} is the conjunction of the two theorems.

The verification script of the repository rebuilds the project and runs \lean{lake comparator}, which checks that the proof establishes the stated theorem and depends on no axioms other than \lean{propext}, \lean{Quot.sound} and \lean{Classical.choice}. By default the script replays the proof through Lean's kernel and through the independent kernel con-ron bundled with the toolchain, in its verified mode. This check was run on 1 January 2027. The module \lean{Sanity} contains further checks on the definitions, among them that Farber sequences and residual chains are admissible. It is built with the project and lies outside the comparison.

Table~\ref{tab:lean} lists, for each numbered statement, the Lean declarations that express or prove it. The last column gives the namespace and the modules. The namespace \lean{HomologyGrowth} contains the compared theorem in \lean{Solution.lean} and the main definitions in \lean{HomologyGrowth/\allowbreak{}Defs.\allowbreak{}lean}. The modules of each other namespace lie in the subdirectory of \lean{HomologyGrowth} that bears its name. The ancillary file \lean{correspondence.csv} gives the full names and line numbers, and also covers unnumbered definitions and some steps of proofs. In that file, \emph{direct} means that the declaration states the same fact, \emph{weakening} that the paper states less than the declaration, \emph{composition} that the fact follows from the listed declarations by elementary steps, and \emph{cited} that it rests on the literature.

{\small
\begin{longtable}{@{}l>{\raggedright\arraybackslash}p{0.44\textwidth}>{\raggedright\arraybackslash}p{0.31\textwidth}@{}}
\caption{Numbered statements and the corresponding Lean declarations.}\label{tab:lean}\\
\toprule
Paper & Lean declarations & Namespace and modules \\
\midrule
\endfirsthead
\toprule
Paper & Lean declarations & Namespace and modules \\
\midrule
\endhead
\bottomrule
\endfoot
Definition~\ref{def:vanish} & \lean{fixRatio}, \lean{Admissible}, \lean{Vanishes} & HomologyGrowth: Defs \\
Theorem~\ref{thm:A} & \lean{vanishes\_\allowbreak{}homology\_\allowbreak{}growth}, \lean{ThmA} & HomologyGrowth: Solution, Defs \\
 & \lean{assemble} & Shared: Assemble \\
 & \lean{ch\_\allowbreak{}A} & FormTheory: AsmA \\
Table~\ref{tab:weights} & \lean{wUnif}, \lean{wSig}, \lean{wO}, \lean{wU}, \lean{wC}, \lean{wD} & HomologyGrowth: Defs \\
Theorem~\ref{thm:B} & \lean{vanishes\_\allowbreak{}homology\_\allowbreak{}growth}, \lean{ThmB}, \lean{ConclB} & HomologyGrowth: Solution, Defs \\
 & \lean{asmB}, \lean{ch\_\allowbreak{}B} & FormTheory: AsmB \\
Lemma~\ref{lem:repl} & \lean{Cx.\allowbreak{}exists\_\allowbreak{}repl}, \lean{Cx.\allowbreak{}stage\_\allowbreak{}succ} & CheapRebuilding: FP, Repl \\
Lemma~\ref{lem:brown} & \lean{Cx.\allowbreak{}fp\_\allowbreak{}of\_\allowbreak{}filt}, \lean{Cx.\allowbreak{}fp\_\allowbreak{}of\_\allowbreak{}cx} & CheapRebuilding: Sub, FP \\
Lemma~\ref{lem:fp} & \lean{fp\_\allowbreak{}finite}, \lean{fp\_\allowbreak{}zpowers}, \lean{Cx.\allowbreak{}FP.\allowbreak{}sub}, \lean{fp\_\allowbreak{}over}, \lean{fp\_\allowbreak{}ext} & CheapRebuilding: Perm, Cyclic \\
Definition~\ref{def:dom} & \lean{DomD}, \lean{Dom} & CheapRebuilding: Retract \\
Lemma~\ref{lem:dom} & \lean{Dom.\allowbreak{}transfer}, \lean{Dom.\allowbreak{}sum}, \lean{Dom.\allowbreak{}cone} & CheapRebuilding: Retract, Bound \\
\eqref{eq:beta} & \lean{beta} & CheapRebuilding: Eval \\
Definition~\ref{def:cheap} & \lean{CheapF}, \lean{Cx.\allowbreak{}CheapAt}, \lean{Cx.\allowbreak{}ChG} & CheapRebuilding: Eval, Comb2 \\
Lemma~\ref{lem:perm} & \lean{cheap\_\allowbreak{}cyc}, \lean{Cx.\allowbreak{}cycX\_\allowbreak{}cheap}, \lean{CheapF.\allowbreak{}transfer}, \lean{CheapF.\allowbreak{}cone}, \lean{Cx.\allowbreak{}cheap\_\allowbreak{}ind}, \lean{Cx.\allowbreak{}ChG.\allowbreak{}sub} & CheapRebuilding: Circle, Cyclic, Eval, Cheap2, Comb, Restrict \\
Proposition~\ref{prop:comb} & \lean{Cx.\allowbreak{}cheapAt\_\allowbreak{}of\_\allowbreak{}cx} & CheapRebuilding: Comb2 \\
Proposition~\ref{prop:poset} & \lean{comb\_\allowbreak{}ch} & CheapRebuilding: Comb2 \\
Lemma~\ref{lem:normal} & \lean{ch\_\allowbreak{}normal}, \lean{ch\_\allowbreak{}cyclic} & CheapRebuilding: Comb2, Cyclic \\
Lemma~\ref{lem:tors} & \lean{exists\_\allowbreak{}torsion\_\allowbreak{}reps} & CheapRebuilding: Torsion \\
Lemma~\ref{lem:vanish} & \lean{vanishes\_\allowbreak{}of\_\allowbreak{}cheapAt}, \lean{theory\_\allowbreak{}vanishes} & CheapRebuilding: Vanish, Final \\
Lemma~\ref{lem:attach} & \lean{acyc\_\allowbreak{}attach}, \lean{acyc\_\allowbreak{}attach\_\allowbreak{}anti}, \lean{acyc\_\allowbreak{}remove\_\allowbreak{}anti} & AcyclicityTheory: Attach \\
Lemma~\ref{lem:sel} & \lean{rank\_\allowbreak{}selection}, \lean{solomon\_\allowbreak{}tits} & AcyclicityTheory: SolomonTits \\
Lemma~\ref{lem:dgm} & \lean{dgm} & AcyclicityTheory: DGM \\
Lemma~\ref{lem:planes} & \lean{SL.\allowbreak{}acyc\_\allowbreak{}frames\_\allowbreak{}aux}, \lean{planesC} & AcyclicityTheory: Planes \\
Definition~\ref{def:block} & \lean{Sp.\allowbreak{}Blocks}, \lean{Sp.\allowbreak{}bgrp} & Shared: Defs \\
Lemma~\ref{lem:sunit} & \lean{exists\_\allowbreak{}normOne\_\allowbreak{}unit\_\allowbreak{}of\_\allowbreak{}infinitePlace}, \lean{exists\_\allowbreak{}normOne\_\allowbreak{}sUnit\_\allowbreak{}of\_\allowbreak{}prime} & ReductionTheory: NormOne \\
Lemma~\ref{lem:torus} & \lean{torusC} & Shared: Torus \\
Lemma~\ref{lem:emb} & \lean{Emb}, \lean{Emb.\allowbreak{}exists\_\allowbreak{}inU} & FormTheory: Core \\
Lemma~\ref{lem:inf} & \lean{infC} & FormTheory: InfD \\
Lemma~\ref{lem:succ} & \lean{ch\_\allowbreak{}succ\_\allowbreak{}of\_\allowbreak{}commute} & FormTheory: Recur \\
Proposition~\ref{prop:rec} & \lean{Rec}, \lean{Rec.\allowbreak{}ch}, \lean{Rec.\allowbreak{}ch\_\allowbreak{}top} & FormTheory: Recur \\
Proposition~\ref{prop:unif} & \lean{recUnif}, \lean{Rec.\allowbreak{}ch\_\allowbreak{}top} & FormTheory: Unif, Recur \\
Proposition~\ref{prop:sig} & \lean{recSig}, \lean{Rec.\allowbreak{}ch\_\allowbreak{}top} & FormTheory: Indef, Recur \\
Definition~\ref{def:comb} & \lean{Born}, \lean{Comb} & ReductionTheory: Coarse \\
Lemma~\ref{lem:comb} & \lean{Combed}, \lean{Comb.\allowbreak{}barFilt}, \lean{Combed.\allowbreak{}fg}, \lean{Combed.\allowbreak{}of\_\allowbreak{}finiteIndex}, \lean{Combed.\allowbreak{}ker} & ReductionTheory: Model, Coarse \\
 & \lean{fp\_\allowbreak{}bar} & CheapRebuilding: Perm \\
Proposition~\ref{prop:fpaniso} & \lean{fpAnisoC} & ReductionTheory: Final \\
Lemma~\ref{lem:thick} & \lean{pushC}, \lean{Iso.\allowbreak{}push} & AcyclicityTheory: Push \\
 & \lean{IDat.\allowbreak{}Push} & Shared: IDat \\
Proposition~\ref{prop:fpiso} & \lean{fpIsoC} & Shared: Iso \\
\end{longtable}
}

The formal statements differ from those in the text in the following respects.

\emph{Main statements.} Group homology is Mathlib's \lean{groupHomology} with trivial coefficients. Groups, fields and algebras are quantified in the universe \lean{Type}; for coefficient fields this loses nothing, since the dimension of homology depends only on the characteristic. The Lean variable \lean{S} holds only the finite places of~$S$, and \lean{InS} adds all archimedean places. Splitting is expressed by \lean{Splits}, which says that $F_v\otimes_F D$ has a nonzero element that is not a unit. The space $V$ is $D^m$, and the sign of the form is an integer parameter equal to $1$ or $-1$. The reduced norm is computed through an $E$-algebra homomorphism from $M_m(D)$ to matrices of size $md$ over an algebraic closure of~$E$. The group \lean{G} consists of the isometries of reduced norm one for every such homomorphism, and the existence of one is part of the conclusion of each theorem. Membership of $x$ in $L_S$ means that $ax\in L$ for some nonzero $a\in\mathcal O_F$ whose prime divisors lie in~$S$. In type (O) any $F$-linear involution of $F$ is allowed, and in type (U) the involution is required to be nontrivial. The four types are separate clauses of \lean{ThmB}.

\emph{Organization.} The parts of the development communicate through an interface. The structure \lean{Theory} in \lean{Shared} abstracts finite type, weight and the permanence properties of Section~\ref{sec:cheap}, and other results are passed as hypotheses. Thus \lean{asmB} derives Theorem~\ref{thm:B} from such hypotheses, and the declarations \lean{ch\_\allowbreak{}A}, \lean{ch\_\allowbreak{}B}, \lean{ch\_\allowbreak{}succ\_\allowbreak{}of\_\allowbreak{}commute}, \lean{Rec.ch}, \lean{recUnif}, \lean{recSig}, \lean{fpAnisoC} and \lean{fpIsoC} are stated relative to them. The declaration \lean{assemble} combines the parts and derives Theorem~\ref{thm:A} from \lean{ch\_\allowbreak{}A}, and \lean{assemble'} supplies the concrete instance of \lean{Theory} from \lean{CheapRebuilding}. Internally the form is read as a form on a left module over the opposite ring $D^{\mathrm{op}}$, linear in its first variable, with the two arguments exchanged.

\emph{Indexing.} A $\Gamma$-complex is stored as one free abelian group on the set of all cells, with a degree function. Its degree $0$ is the augmentation, so Lean degree $r+1$ is homological degree~$r$. Evaluated complexes keep these shifted degrees. Hence a finite partial resolution of length $n$ is \lean{Res X (n+1)}, cheapness of a group below degree $k$ is \lean{CheapAt G (k+1)}, and the generic predicates \lean{Dom} and \lean{CheapF} are applied with the same shift. Having weight $w$ is \lean{ChG G w}. For simplicial complexes and posets, chains are indexed by the number of vertices, and \lean{Acyc C (k+2)} means that the complex is $k$-acyclic. The bounds in Lemma~\ref{lem:planes} are shifted accordingly in \lean{SigOK}.

\emph{Finite type.} In place of the last sentence of Lemma~\ref{lem:repl}, \lean{exists\_\allowbreak{}repl} carries along the construction any property of complexes that is preserved by each cone. Length $n$ in the lemma corresponds to the argument $n+1$ of \lean{exists\_\allowbreak{}repl}. The replacement uses only the cells of $X$ up to degree~$n$, and $q$ is required to be a chain map up to that degree. Lemma~\ref{lem:brown} is derived from the more general \lean{fp\_\allowbreak{}of\_\allowbreak{}system}, for a system of complexes mapping to a common complex. For a single complex, \lean{fp\_\allowbreak{}of\_\allowbreak{}cx} produces a resolution of each length separately.

\emph{Domination.} The group $Q$ is free on a finite basis \lean{E}, and the homotopy $\eta$ is \lean{h}. The predicate \lean{Dom} asserts the existence of a domination of rank at most a given real number and norm at most a given integer. Accordingly the formal versions of Lemma~\ref{lem:dom} compare such bounds. In part (c) the map $f$ need only commute with differentials below degree~$k$. The cost~\eqref{eq:beta} counts the points fixed by $\gamma^j$ for some $0<j<T$. In Lemma~\ref{lem:perm}(d) the subgroups $H_j$ are stabilizers of cells of a $\Gamma$-complex. The bounds for an individual subgroup in the proof of Lemma~\ref{lem:vanish} are intermediate steps of \lean{vanishes\_\allowbreak{}of\_\allowbreak{}cheapAt}.

\emph{Acyclicity.} The proofs of Section~\ref{sec:acyc} use chains on finite sets, which are then compared with the chains on lists used by the rest of the development. The induction behind Lemma~\ref{lem:sel} is carried out in an abstract ranked modular lattice \lean{Ranked}. The declaration \lean{dgm} holds over any division ring of characteristic zero. Lemma~\ref{lem:planes} is proved for an abstract orthocomplemented modular lattice \lean{SigLat} with additive signature indices.

\emph{Forms and recursion.} In Lemma~\ref{lem:sunit}(a) the condition $z\in\mathcal O_K^\times$ is expressed by valuations. In Lemma~\ref{lem:emb}, $\sigma$ may be any involutive automorphism, the embedding is a multiplicative linear map into the endomorphisms of $V$ whose unit is a nonzero idempotent with image in~$U$, and integrality of $z$ and $z^{-1}$ means that $\pi z$ and $\pi z^{-1}$ are algebraic integers for some $\pi\in\mathcal O_F$ supported on~$S$. Lemma~\ref{lem:succ} is stated for subgroups $N\subseteq H$ of a common group. The hypotheses of Proposition~\ref{prop:rec} form the structure \lean{Rec}, in which the posets $P(U)$ are subsets of one poset with an action of $G(F)$, and finiteness of type of the groups $\Gamma_{\mathcal B}$ is a hypothesis. Propositions~\ref{prop:unif} and~\ref{prop:sig} follow by applying \lean{Rec.\allowbreak{}ch\_\allowbreak{}top} to the instances \lean{recUnif} and \lean{recSig}.

\emph{Finiteness properties.} The constructions of Section~\ref{sec:fp} are carried out for abstract rational data, \lean{Dat} in the anisotropic case and \lean{IDat} in the isotropic case, which are then instantiated. Positive definite forms are represented by invertible real matrices $A$ through $x\mapsto\lVert Ax\rVert^2$. The integer $\mu$ is \lean{m}, the involution $\kappa$ is \lean{sw}, and in the treatment of finite places $s$ is called $\pi$. The structure \lean{IDat.Push} allows an arbitrary convex domain with a linear action; the instance \lean{Iso.push} uses the compatible forms. The predicate \lean{Combed} says that a group admits a filtration with a coarse combing, and finite type follows from it through the filtration \lean{BarFilt} of the bar complex. The passage to retracts at the end of Section~\ref{sec:fp} is \lean{fp\_\allowbreak{}retract}.

The facts recalled in Section~\ref{sec:relation} and the comparisons with the literature throughout the paper lie outside the formal proof and are not used in it.

\emph{Outside code.} The development depends on Mathlib and on the Tau Ceti library of the Tau Ceti contributors~\cite{TC}, both under the Apache License 2.0. From Tau Ceti it uses facts on central simple algebras and integral traces, duality of lattices, local isotropy of quadratic forms, squares in local fields, and places of extensions of number fields. The library is used unmodified, and the Tau Ceti project has not reviewed or endorsed this work. Auxiliary chain, coboundary, prism, subdivision and homotopy operators in the modules \lean{Coarse} of \lean{ReductionTheory} and \lean{Subdiv} of \lean{AcyclicityTheory} are adapted from the anonymous repository~\cite{GLN} under the same license. Each of these files names its originals and the changes made.

\section*{Statement on the use of AI}

This work was produced by AI agents in a multi-agent proof search set up by the submitter, who is responsible for its publication. No human mathematical contribution is claimed. Dates below are in US Eastern time.

\emph{Discovery and proof.} On the evening of 30 December 2026 an agent running on Grok was exploring torsion growth in the homology of congruence subgroups of $\mathrm{SL}_3(\Z)$. In that work it used Rudd's study of cycle complexity and torsion growth~\cite{Rud} and cited Kammeyer's counterexample to determinant approximation~\cite{Kam}. It then studied the lattices and tori of~\cite[Section~6.2]{AGN} while looking, without success, for bounds on first homology with twisted coefficients. Next it turned to extending~\cite[Theorem~11.4]{ABFG}, \cite[Remark~5.15]{CR} beyond the rational rank, taking up~\cite[Conjecture~1.15]{CEP} and the motivation stated in~\cite[Section~1.5]{CEP}. It wrote an unpublished working draft on groups of positive rational rank, using the join of two copies of the rational Tits building. That draft cites~\cite{BS,Slu} and, in passing, two recent preprints on complexes of decompositions~\cite{BMP,PSW}. The notion of admissible sequence, most of Section~\ref{sec:cheap} including Proposition~\ref{prop:comb}, and some of the isotropic cases of Theorem~\ref{thm:A} were first worked out there. Later the same evening the agent started from the question in~\cite[Section~8.4]{AGN}, the lattices of~\cite[Section~6.2]{AGN} and the conjectures~\cite[Conjecture~1.15]{CEP}, \cite[Conjecture~83]{BS}, found the proofs of Theorems~\ref{thm:A} and~\ref{thm:B}, and wrote an informal account. The record of this work consists of the agent's drafts and brief notes; no log of its commands was kept.

\emph{Formalization.} On 1 January 2027 a team of five agents running on Grok formalized Theorems~\ref{thm:A} and~\ref{thm:B} in Lean~4 with Mathlib and the Tau Ceti library. The Lean proof follows the plan of the informal account and replaces several cited theorems by direct arguments. On the same day another agent running on Grok converted the proof to the module system, renamed namespaces and the theorem, added attribution notices, gathered checks written by a reviewing agent into the module \lean{Sanity}, and wrote the documentation of the repository.

\emph{Literature search.} AI agents searched the literature on 31 December 2026 and 1 January 2027, in two broad passes of 457 and 418 queries, a search of public code, and a refresh of 20 queries. The search covered arXiv, citations in Semantic Scholar, Crossref and zbMATH, DataCite, Zenodo, Hexagon, the Palomar registry, other preprint servers, MathOverflow, collections of open problems, more than 250 public repositories of proofs, GitHub, and homepages of authors of the main sources. On 1 January 2027 AI agents found~\cite{OAI1,OAI2} and compared them with this work. Their proofs were not verified step by step. A further refresh on 2 January 2027 found no new relevant work. Works with a listed preprint were read in that version; the journal versions of~\cite{AGN,BV,CR} were seen only through reviews or citing papers. Of~\cite{Tan} only the abstract was read. Some personal pages of authors could not be opened, and the search cannot exclude unpublished work.

\emph{Review.} Reviewers running on Grok read the informal account on 31 December 2026. On 1 January 2027 separate reviewers running on Grok checked fidelity to the sources and novelty of the formalization. Five further agents running on Grok, independent of those that wrote the proof, each examined one of fidelity, vacuity, soundness, generality and style, and all accepted the proof in its form before the conversion to the module system. Two more AI agents then checked the repository. No human expert has reviewed this work.

\emph{Writing.} On 2 January 2027 an agent running on Grok wrote this paper from the Lean proof and the earlier informal account, and checked its statements against the formalization.

\end{document}